\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{booktabs,enumitem,array,tabularx,float}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
 urlcolor=blue!45!black,pdftitle={Quadratic Chevalley over the Binary Field Is PPA-Complete},
 pdfauthor={Mohammad Hajiaghayi}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=1.6em,topsep=4pt,itemsep=2pt,parsep=0pt}
\AtBeginDocument{
 \setlength{\abovedisplayskip}{8pt plus 2pt minus 2pt}
 \setlength{\belowdisplayskip}{8pt plus 2pt minus 2pt}
 \setlength{\abovedisplayshortskip}{4pt plus 2pt minus 1pt}
 \setlength{\belowdisplayshortskip}{5pt plus 2pt minus 1pt}
 \postdisplaypenalty=10000
 \clubpenalty=10000
 \widowpenalty=10000
}
\newcommand{\F}{\mathbb F_2}
\newcommand{\PPA}{\mathsf{PPA}}
\newcommand{\PPAD}{\mathsf{PPAD}}
\newcommand{\Chevalley}{\text{\normalfont\scshape Chevalley}}
\newcommand{\Leaf}{\text{\normalfont\scshape Leaf}}
\newcommand{\EndOfLine}{\text{\normalfont\scshape End-of-Line}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\renewenvironment{abstract}{\begin{center}\bfseries Abstract\end{center}
 \begin{quotation}\normalfont\normalsize}{\end{quotation}}
\newcounter{algorithm}
\newenvironment{algorithm}[1][]{\par\medskip\noindent
 \begin{minipage}{\linewidth}\refstepcounter{algorithm}
 \hrule\smallskip
 \renewcommand{\caption}[1]{\noindent\textbf{Algorithm~\thealgorithm.} ##1\par\smallskip}}
 {\smallskip\hrule\end{minipage}\par\medskip}
\newenvironment{algorithmic}[1][]{\begin{enumerate}[label=\arabic*.,leftmargin=2em]}
 {\end{enumerate}}
\newcommand{\Require}{\item[]\textbf{Input:} }
\newcommand{\Ensure}{\item[]\textbf{Output:} }
\newcommand{\State}{\item}
\title{\Large\bfseries Quadratic Chevalley over the Binary Field\\Is PPA-Complete}
\author{Mohammad Hajiaghayi\\
 \normalsize University of Maryland, College Park\\
 \normalsize\href{mailto:hajiagha@umd.edu}{hajiagha@umd.edu}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
The Chevalley--Warning theorem guarantees that a system of polynomial
equations over the binary field has an even number of common zeros when
the sum of its degrees is smaller than the number of variables. We prove
that finding a second common zero is \(\PPA\)-complete even for \(m\)
explicit polynomials of degree at most two in \(2m+1\) variables. Each
equation is the determinant of a two-by-two matrix of affine forms
equated to one, and the supplied solution can be the origin. The
reduction gives inverse polynomial-time bijections between all leaves
of the input graph and all common zeros. This settles the completeness
question open since Papadimitriou's 1994 membership result, listed in
Demaine, Gasarch, and Hajiaghayi's book and discussed again at ITCS~2026.
The construction routes a succinct graph in a colored Boolean cube and
implements each read of a selector bit by one quadratic equation. These
equations permit at most one decrease in each state sequence. Repeated
tests provide a common selector, while two additional coordinates and
outside reads exclude every decrease without exceeding the degree
budget. We also obtain a five-vector formulation of the complete problem,
identify the additional dual output in a directed Fourier construction,
and prove limitations on independent weights and a specified class of
correlated signs.
\end{abstract}

\section{Introduction}\label{sec:introduction}

The Chevalley--Warning theorem turns a degree inequality into an existence
guarantee: over the binary field, if the sum of the degrees of a system
of polynomials is smaller than the number of variables, its number of
common zeros is even. Given one zero, another must exist. The
computational question asks how difficult it is to find that second
zero when the polynomials are given explicitly as lists of monomials.
We prove that this original problem, \(\Chevalley\), is complete for
\(\PPA\), the class based on the parity argument for undirected graphs.
The result holds for quadratic systems with one variable more than
twice the number of equations.

Papadimitriou introduced the explicit-polynomial problem and proved its
membership in \(\PPA\) in 1994~\cite[Theorem~12]{Papadimitriou1994}.
Its completeness status has remained open since that result, for more
than three decades. Demaine, Gasarch, and Hajiaghayi list the question
as Open Problem~22.51 in the February 2026 draft of their
book~\cite{DGH2026}.\footnote{The same question is Open Problem~23.51
in the October 2023 draft~\cite{DGH2023}. We cite the dated February 2026 draft so that
the problem number is unambiguous.}
The question also appears in Aldi, Gharibian, and Rudolph's ITCS~2026
paper, whose introduction describes completeness of the original problem
as unexpected~\cite[p.~7:3]{AGR2026}. Our theorem settles this question
with the original degree condition and the original requirement to
return a different common zero.

\subsection{Main result}

Write \(\F\) for the field with two elements. The canonical problem
\(\Leaf\) supplies a circuit describing an undirected graph of maximum
degree two and one leaf, and asks for another leaf. The class \(\PPA\)
consists of the total search problems polynomial-time reducible to
\(\Leaf\)~\cite{Papadimitriou1994,BCEIP1995}.

\begin{theorem}\label{thm:main}
\(\Chevalley\) over \(\F\) is \(\PPA\)-complete even for \(m\) equations
in \(2m+1\) variables with the following restriction. For each
\(j\in\{1,\ldots,m\}\), four affine forms \(A_j,B_j,C_j,D_j\) specify
the equation
\begin{equation}\label{eq:main-form}
                  A_jB_j+C_jD_j=1.
\end{equation}
Each left side has degree at most two, since it is the sum of two
products of affine forms. The supplied common zero may be the origin.
There is a polynomial-time reduction from \(\Leaf\) with polynomial-time
maps that are inverse bijections between all input leaves and all output
common zeros, including the supplied leaf and supplied zero.
\end{theorem}

Each equation in \eqref{eq:main-form} has degree at most two and expands
to a polynomial-size list of monomials. Its left side is the determinant
of the affine matrix with rows \((A_j,C_j)\) and \((D_j,B_j)\).
Thus the determinant notation describes a restricted quadratic equation;
it does not introduce a succinct representation of a higher-degree
polynomial. All permitted answers are ordinary binary common zeros.
The degree condition is syntactically checkable, and no symmetry
certificate or additional type of answer is required.

The bijection is useful in its own right. It gives each input leaf a
unique algebraic encoding and guarantees that every other zero decodes
to a different leaf. The main difficulty is to obtain this correspondence
while retaining more variables than the sum of the ordinary polynomial
degrees. The proof meets this condition with exactly \(2m+1\) coordinates
for its \(m\) read equations.

\subsection{Further consequences and directed search}

The determinant form also yields a compact combinatorial complete
problem. Given \(m\) groups of five indexed vectors in a binary vector
space of dimension \(2m-1\), with the five vectors in each group summing
to zero, find a nonempty zero-sum selection using at most one vector
from each group. Theorem~\ref{thm:five} proves this problem
\(\PPA\)-complete, including on full-rank instances, meaning that the
input vectors span the ambient space, with an even number of groups.

We then examine a directed parity argument for the same algebraic
structure. Let \(\PPAD\) denote the class defined by finding another
endpoint in a succinct directed graph with in-degree and out-degree at
most one and a supplied source. A local Fourier identity gives a
\(\PPAD\) procedure whose outputs lie in either the original linear
space or its orthogonal complement
(Proposition~\ref{prop:primal-dual}). In the five-vector formulation, the
additional output is a nonzero linear functional taking value one on
either zero or four vectors in each group. This alternative is essential
to the stated directed search problem.

Sections~\ref{sec:weights} and~\ref{sec:rigidity} determine what two
natural changes of this Fourier argument can achieve. Theorem~\ref{thm:weights} gives full-rank instances
on which arbitrary independent complex weights leave either the zero
function or exponentially many nonzero Fourier coefficients.
Theorem~\ref{thm:rigidity} shows that a specified normalization of
correlated signs forces those signs to factor into independent local
signs. These results concern the stated weighting methods. They neither
remove the dual output nor settle the relation between \(\PPA\) and
\(\PPAD\). The main completeness proof is independent of these results.

\subsection{Related work}

\paragraph{The original problem and its complete extensions.}
Papadimitriou's membership proof represents polynomial evaluation by
parity and supplies local pairings in an implicitly described
graph~\cite{Papadimitriou1994}. Belovs, Ivanyos, Qiao, Santha, and
Yang prove \(\PPA\)-completeness for versions of Chevalley and the
Combinatorial Nullstellensatz represented by a special class of
arithmetic circuits~\cite{BIQSY2017}. They distinguish these problems
from explicit Chevalley and discuss the latter's unresolved completeness
status. Their circuit reduction already gives a correspondence between
leaves and zeros.

G\"o\"os, Kamath, Sotiraki, and Zampetakis prove that
\textsc{ChevalleyWithSymmetry} is complete for the corresponding
modulo-prime parity class for every prime~\cite[Theorem~3]{GKSZ2020}.
Their input consists of explicit polynomial systems and a permutation
condition supporting a generalized Chevalley--Warning argument. Their
hardness construction already uses quadratic polynomials, and its hard
instances have only common-zero answers. The new point of
Theorem~\ref{thm:main} is therefore the ordinary degree-sum condition,
with no additional symmetry input. The simultaneous restrictions on the
number of equations, number of variables, and affine-product form make
that distinction explicit.

\paragraph{Parity principles and natural complete problems.}
The study of total search classes distinguishes an existence argument
from an efficient method for finding its witness
~\cite{Papadimitriou1994,BCEIP1995}. Completeness results for
consensus halving, necklace splitting, and the discrete ham-sandwich problem
show the strength of undirected parity in geometric and fair-division
settings~\cite{FG2018,FG2019}. Theorem~\ref{thm:main} gives the
corresponding classification for the original binary Chevalley problem
under its familiar degree hypothesis. Aldi, Gharibian, and Rudolph
study different algebraic existence principles, over the complex
numbers, and discuss the finite-field Chevalley question as related
background~\cite{AGR2026}. Their setting does not impose the binary
degree condition considered here.

\section{Our Approach and Techniques}\label{sec:approach}

The proof has two coupled requirements. It must encode an arbitrary
succinct undirected graph of maximum degree two, and it must do so using
equations whose sum of degrees stays below the number of variables. A usual gate-by-gate
encoding is inadequate for the second requirement: every newly enforced
gate relation consumes degree as well as introducing variables. The
construction instead represents occurrences of selector bits by
monotone state sequences and lets the global parity conditions enforce
their consistency.

\paragraph{From a succinct graph to formulas on a cube.}
We replace every vertex by two ports and express the graph using two
involutions, one of which fixes exactly one port per input leaf. Each
moved pair is routed along a path in a Boolean cube. A marked
representative identifies a fixed port. There are exactly two events at
every occupied point: two incident edges, or an incident edge and a mark.

The event predicates must be polynomial-size formulas. To achieve this,
a cube point contains input bits and gate values of the neighbor circuit.
Local tests check each present gate against its indicated inputs.
Routes write, erase, and copy prefixes while retaining a complete
encoding of one endpoint. Thus a route is recognizable by a
polynomial-size formula without expanding the neighbor circuit into a
formula. We then subdivide edges so that the three nonzero vectors in
\(\F^2\) serve as fixed colors of coordinate directions. The two events
at an occupied point have different colors. An edge predicate is
independent of the bit in its own direction, a property used in the
final exclusion argument.

\paragraph{Quadratic reads allow only one kind of inconsistency.}
An occurrence of a selector bit has a state before and after the read,
an input value, and an output. One determinant equation enforces the
following rule: when the two states agree, a zero state gives output
zero and a one state gives the input. A change from zero to one is
impossible. A change from one to zero is allowed only on input one,
and its output may be either bit. Thus a coordinate can change
at most once, however many times it is read.

Each event formula is implemented by an acyclic path calculation.
Inputs to its reads are homogeneous linear forms in the event's start
and preceding outputs. In particular, a calculation starting at zero
has all inputs and outputs zero, even before consistency of the selector
reads has been established. Its reads cannot change state.

\paragraph{Repeated tests expose a common selector.}
Repeat every event calculation one more time than the number of cube
coordinates, and order the reads globally by round. There can be at most
one change per coordinate, so some whole round has none. That round
uses a common selector for all event calculations. Any calculation
finishing with one must have passed every earlier round, since a zero
propagates through all remaining rounds. Hence all events finishing with
one occur at the same selector. Call such events \emph{active}.
There are at most two of them, and their colors are distinct.

\paragraph{Two extra coordinates create the required degree surplus.}
Introduce a binary two-vector and add its inner product with an event's
color to that event's start before imposing feedback. For each coordinate,
add one read before and one read after its ordinary calculations. Their
common input is a linear form in the extra two-vector whose coefficient
row is linearly independent of that coordinate's color. The last affine condition compares the
parity of active events with the sum of these outside outputs.

If the extra vector is nonzero, only one color can be active. If no
ordinary read changes, the two true event colors both annihilate the
vector, a contradiction. If an ordinary read changes, the corresponding
outside reads detect it and contradict the last affine condition.
Therefore the extra vector is zero. The same condition now makes the
number of active events odd, hence exactly one. An edge cannot be the
unique active event: its calculation does not read its own coordinate,
while all other calculations start at zero, leaving that coordinate no
input on which to change. Only a mark remains.

\paragraph{The dimension count is exact.}
All resulting state sequences are constant, and every marked selector
has a unique encoding. Let \(m\) denote the number of reads in the
construction. To obtain the final instance, eliminate the
affine conditions. Their independence follows from the fact that every
event formula vanishes at the selector origin: as a formal linear
expression, its final output then depends only on ordinary read outputs,
not on its start. Feedback eliminates the starts, endpoint conditions
eliminate the initial states, and the last condition eliminates one
outside output. Exactly \(2m+1\) independent coordinates remain for the
\(m\) quadratic read equations. The two extra coordinates supply the
necessary surplus even though the equations force them to vanish at
every solution.

\paragraph{Organization.}
Section~\ref{sec:membership} fixes the search conventions and proves
membership. Sections~\ref{sec:cube}--\ref{sec:dimension} give the
hardness reduction and its exact solution correspondence.
Sections~\ref{sec:directed} and~\ref{sec:five} give the directed
alternative and the five-vector formulation.
Sections~\ref{sec:weights} and~\ref{sec:rigidity} analyze the two
weighting methods.

\section{Preliminaries and membership in PPA}\label{sec:membership}

Throughout the paper, \(\F\) denotes the field with two elements. A polynomial
is \emph{explicit} if its monomials and coefficients are listed in the input.
Its degree is its total degree after cancellation of identical monomials.
On binary assignments, positive powers may be replaced by first powers;
this preserves values and cannot increase degree. We use polynomial-time
many-one reductions between total search problems: the reduction constructs
one instance, and a polynomial-time decoder must map every permitted answer
to an answer to the original instance.

\paragraph{The search problems.}
An instance of \(\Chevalley\) consists of explicit polynomials
\(f_1,\ldots,f_m\) in \(N\) variables over \(\F\), together with a common
zero \(z^0\). The degree condition is
\[
                    \sum_{j=1}^{m}\deg f_j<N,
\]
where the strict inequality is the hypothesis of the Chevalley--Warning
theorem. The required output is a different common zero. A zero polynomial
can be omitted. The supplied common zero and the degree condition are
checkable in polynomial time.

For \(\Leaf\), a Boolean circuit gives at most two neighbors of each
bit-string vertex of an undirected simple graph. A degree-one vertex is
supplied, and another degree-one vertex is sought. Local neighbor lists can
be normalized by removing loops and repetitions and retaining only
mutually listed edges. The class \(\PPA\) consists of the total search
problems reducible to \(\Leaf\). The corresponding directed problem,
\(\EndOfLine\), uses a graph of in-degree and out-degree at most one, with
a supplied source of out-degree one. Its other vertices of total degree
one are the permitted answers; isolated vertices are excluded.
It defines \(\PPAD\). These are the graph formulations introduced by
Papadimitriou~\cite{Papadimitriou1994}. Subdivision removes any coincidence
between separately specified edges without changing the endpoints.

We include a direct membership proof because its precise correspondence
between zeros and endpoints is useful again in Section~\ref{sec:directed}.

\begin{lemma}[Membership with one leaf per zero]\label{lem:membership}
Every explicit \(\Chevalley\) instance over \(\F\) reduces in polynomial
time to a \(\Leaf\) instance whose leaves are in polynomial-time bijection
with all common zeros, including the supplied one.
\end{lemma}
\begin{proof}
For each polynomial, list the monomials of \(1+f_j\), after multilinearizing
and cancelling equal terms. At an assignment \(u\), call a monomial
\emph{active} if it evaluates to one. Let \(A_j(u)\) be the ordered list of
active monomials in the \(j\)-th list. Then
\[
                 |A_j(u)|\equiv 1+f_j(u)\pmod 2,
\]
because evaluation of a polynomial over \(\F\) is the parity of its active
monomials.

A valid vertex name is a triple \((u,L,b)\), where \(L\) chooses one active
monomial from every list and \(b\) is a bit. Invalid names are isolated.
Join the two valid names that differ only in \(b\). We add a second,
partial matching separately on the two sides.

On the side with \(b=1\), the side used for assignment changes, flip the first
variable absent from all monomials chosen by \(L\). Such a variable exists
by the degree condition. The chosen monomials remain active, and their
supports do not change, so this operation is a fixed-point-free
involution.

On the side with \(b=0\), the side used for monomial changes, first ask whether
some active list has even cardinality. If so, use the first such list and
pair its monomials consecutively. Change the choice in that list to its
partner. If every active list has odd cardinality, reserve its first
monomial, pair the remaining monomials consecutively, and change the
choice in the first list in which it is not reserved. When all choices
are reserved, leave the vertex unmatched on this side. Each rule is
involutive: the selected list and the applicability of the rule are
unchanged by the operation.

The unmatched names on the monomial-change side are the canonical reserved choices
at common zeros. There is one such name per common zero, since all active
list sizes are odd precisely at a common zero. These names, and only these
names, have degree one after adding the edge that flips the side bit. All local
rules, the name of the supplied leaf, and the two maps of the
correspondence are computable from the explicit lists in polynomial time.
\end{proof}

\section{Routing a succinct graph in a colored Boolean cube}\label{sec:cube}

The hardness proof begins with a geometric representation of a succinct
graph. A Boolean circuit is a directed acyclic graph of gates whose
outputs may be reused. A Boolean formula is a tree, so each gate output
is used at most once. We use binary AND and OR gates, negations, and
binary constants. An \emph{event} at a cube point is either an incident edge or a
mark. Marks represent the leaves of the input graph. We use the three
nonzero vectors of \(\F^2\) as colors; any two distinct colors are linearly
independent.

\begin{lemma}[Colored cube representation]\label{lem:cube}
From a \(\Leaf\) instance, one can construct in polynomial time a cube
dimension \(n\), at least two, colors \(d_1,\ldots,d_n,d_*\), and
polynomial-size Boolean formulas \(E_1,\ldots,E_n,E_*\) on a selector
\(t\in\F^n\), with the following properties.
\begin{enumerate}
\item The formula \(E_i\) tests the edge in direction \(i\) and does not
use \(t_i\). All formulas vanish at the origin.
\item At each point, either no event occurs or exactly two events occur,
and the two events have distinct colors.
\item Points at which the mark occurs are in polynomial-time
bijection with the input leaves.
\end{enumerate}
The edge in direction \(i\) always has color \(d_i\), and every mark has
color \(d_*\).
\end{lemma}

\begin{proof}
We give the construction in three steps. The distinction between formulas
and circuits is essential: the resulting event tests must be formulas,
even though the input graph is specified by a circuit.

\subsection{Two involutions and an encoding of gate values}

Give each input vertex two ports, indexed by the first bit of the port
name. Define an involution \(f\) on ports as follows. Pair the ports of
each actual edge across that edge, using the local neighbor order to
identify its two ports. Pair the two ports at an isolated vertex. At a
leaf, fix its unused port. Let \(g\) flip the port bit. Thus every port
belongs to a moved pair of \(g\), and the fixed points of \(f\) are in
bijection with the input leaves. At a fixed point of \(f\), place a mark.
Together with these marks, the moved pairs of \(f\) and \(g\), with their
identities retained, give two events at every port. Parallel pairs cause
no difficulty.

Fix a fan-in-two circuit computing both involutions and the comparisons
of an input with its two images. For a port \(v\), let \(R(v)\) encode its
input bits followed by all gate values in topological order. Each bit
uses two coordinates: \(01\) represents zero, \(10\) represents one,
\(00\) represents an empty position, and \(11\) is invalid.
Write \(\ell\) for the number of
positions, padding the circuit if necessary so that \(\ell\) is positive.

A complete encoding can be checked by a conjunction of local tests:
every position is either \(01\) or \(10\), and every gate value agrees with its operation
on the indicated earlier positions. The size of this formula is linear
in \(\ell\), because each gate test reads its inputs from their positions.
It does not recursively recompute them. The same observation applies to
a prefix: every present position is either \(01\) or \(10\), present
input bits are checked against their specified values, present gate
values are checked locally, and all later positions are empty.

Use two fields \(A,B\), each large enough for a complete encoding, and
separate three-bit phase fields for \(f\) and \(g\). The representative of
\(v\) has \(R(v)\) in \(A\), with \(B\) empty and both phase fields zero.

\subsection{Disjoint routes and their formula descriptions}

For either involution \(\sigma\), order each moved pair as \(v<w\), where
the inequality refers to lexicographic order on port names. Route this
pair between its representatives using the phase sequence
\[
       000,\ 001,\ 011,\ 010,\ 110,\ 100,\ 000,
\]
whose consecutive strings differ in one bit. The unused phase field
stays zero. Within each nonzero phase, perform the action in
Table~\ref{tab:phases}; phase changes occur before and after the indicated
actions.

\begin{table}[H]
\centering
\begin{tabular}{@{}cll@{}}
\toprule
Phase & Action & Complete encoding retained\\
\midrule
\(001\) & Write \(R(w)\) in \(B\), in position order & \(R(v)\) in \(A\)\\
\(011\) & Erase \(A\), in reverse position order & \(R(w)\) in \(B\)\\
\(010\) & Copy \(B\) to \(A\), in position order & \(R(w)\) in \(B\)\\
\(110\) & Erase \(B\), in reverse position order & \(R(w)\) in \(A\)\\
\(100\) & Leave the two fields unchanged & \(R(w)\) in \(A\)\\
\bottomrule
\end{tabular}
\caption{A route between two port representatives. A present position
contains one nonzero bit, so each write or erasure is a single cube edge.
The retained complete encoding identifies the route throughout.}
\label{tab:phases}
\end{table}

Each route has length
\[
                         L=4\ell+6,
\]
where the four passes through the fields contribute the first term and
the six phase changes contribute the second. In particular, the length
is even. In the first phase, the complete encoding of \(v\) specifies
the required input \(w\). In the second phase, the complete encoding of
\(w\) specifies \(v\), by involutivity. In the last three phases, that
same complete encoding identifies the pair. Prefix length determines the
position within a phase. Consequently, distinct routes have disjoint
interiors; routes for different involutions also have disjoint interiors
because their nonzero phase fields differ.

The prefix tests do not evaluate the original circuit as a formula.
In the first phase, check the full encoding in \(A\), read the output
\(\sigma(v)\) from it, and check the present input positions of \(B\)
against that output. Check each present gate in \(B\) against its earlier
positions. In the second phase, exchange the roles of \(A\) and \(B\)
and read \(\sigma(w)\) from the complete encoding. In the third and
fourth phases, check the partial field against the corresponding prefix
of the complete field. In the first phase, the comparison output must
certify \(v<\sigma(v)\), which identifies the retained port as the smaller
endpoint. In every later phase, it must certify \(\sigma(w)<w\), which
identifies the retained port as the larger endpoint. These strict
comparisons also exclude fixed points from the routed pairs.

An edge test in a specified direction is obtained by enumerating the
phase and prefix positions at which that direction can change. Each case
uses polynomially many local tests. Their disjunction is a
polynomial-size Boolean formula. To make the test independent of its own
coordinate, form the candidate unordered edge by setting that coordinate
first to zero and then to one, and test whether these are the two
endpoints of the indicated step. This determines the same edge at both
endpoints and never queries the original value of the coordinate.
The origin is on no route, since at least one field always contains a
complete nonempty encoding.

\subsection{A fixed color for each coordinate direction}

Call the three colors \(a,b,c\). Give the endpoint edges of every
\(g\)-route color \(a\), and those of every \(f\)-route color \(b\).
For the first \(L-2\) edges of a route, alternate its prescribed endpoint
color with the other color among \(a,b\). Give the final two edges colors
\(c\) and the prescribed endpoint color, respectively. Consecutive edges
then have different colors, including at the representatives. Color every
mark \(b\). The two events at a marked representative are its \(g\)-edge
and its mark, so they also have different colors.

At this stage, a coordinate direction may carry different colors.
Let \(C_{i,d}\) be the formula for incidence to an old edge in direction
\(i\) of color \(d\). Retain the phase-position cases of the appropriate
color to obtain this formula; it is independent of coordinate \(i\).

Give every old direction the fixed color \(a\). For each pair \((i,d)\),
add fresh directions \(h_{i,d}\) and \(k_{i,d}\). Give the first color
\(d\), and the second a color \(\kappa_{i,d}\) distinct from \(a\) and
\(d\). Replace the old edge by the five successive flips
\[
       h_{i,d},\quad k_{i,d},\quad i,\quad k_{i,d},\quad h_{i,d},
\]
which return the fresh coordinates to zero at the other endpoint.
Figure~\ref{fig:subdivision} shows the route. The replacement is invariant
under reversal and preserves both endpoint colors.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.6cm,y=1cm,>=Stealth,
 every node/.style={font=\small},dot/.style={circle,fill,inner sep=1.5pt}]
\foreach \j in {0,...,5}{\node[dot] (v\j) at (\j,0) {};}
\draw[thick] (v0)--node[above]{\(h_{i,d}\)} node[below]{\(d\)}(v1);
\draw[thick] (v1)--node[above]{\(k_{i,d}\)} node[below]{\(\kappa_{i,d}\)}(v2);
\draw[thick] (v2)--node[above]{\(i\)} node[below]{\(a\)}(v3);
\draw[thick] (v3)--node[above]{\(k_{i,d}\)} node[below]{\(\kappa_{i,d}\)}(v4);
\draw[thick] (v4)--node[above]{\(h_{i,d}\)} node[below]{\(d\)}(v5);
\node[below=15pt] at (v0) {old endpoint};
\node[below=15pt] at (v5) {old endpoint};
\end{tikzpicture}
\caption{Replacing a colored edge by five cube edges. Labels above edges
give their coordinate directions; labels below give their fixed colors.
The fresh coordinates identify the replacement in its interior.}
\label{fig:subdivision}
\end{figure}

Here are explicit predicates for the new edges. For a fixed pair
\((i,d)\), require all fresh coordinates outside that pair to be zero.
The \(h_{i,d}\)-edge predicate is \(C_{i,d}\) together with the requirement
that \(k_{i,d}\) be zero. The \(k_{i,d}\)-edge predicate is \(C_{i,d}\)
together with the requirement that \(h_{i,d}\) be one. The old
\(i\)-edge predicate is the disjunction over \(d\) of \(C_{i,d}\) together
with the requirement that both fresh coordinates of that pair be one
and all others be zero. Each predicate ignores its own coordinate.
Keep the old marks only where all fresh coordinates are zero.

At a replacement interior, fresh coordinates are nonzero in exactly one
pair, identifying \((i,d)\); the old projection identifies its unique old
edge. Thus the replacement
interiors are disjoint. At every interior point exactly two consecutive
edges occur, with distinct colors. At old points the original incidences
and colors are preserved. All tests retain polynomial formula size, and
the origin still has no event. Finally, a marked representative uniquely
encodes a fixed port of \(f\), hence an input leaf. Encoding and decoding
are polynomial-time operations. Relabel the final coordinates to obtain
the asserted formulas and colors.
\end{proof}

\section{One quadratic equation for each read}\label{sec:reads}

A direct algebraic encoding would use the same selector bit throughout
each event calculation. Enforcing that agreement with separate equations
would consume the degree budget. Instead, we give each occurrence
successive states and use one quadratic equation to implement its read.
The equation permits disagreement in one controlled form.

Let \(P\) and \(P'\) be the states immediately before and after a read.
Let \(H\) be its input, specified as an affine form in other variables,
and let \(y\) be its output variable. Impose
\begin{equation}\label{eq:read}
              P(1+H+y)+(1+P')(1+y)=1,
\end{equation}
where the left side is the determinant of the affine matrix
\[
              \begin{pmatrix}
                 P&1+P'\\
                 1+y&1+H+y
              \end{pmatrix}.
\]
The sign in a two-by-two determinant is a plus over \(\F\).

\begin{lemma}[Read equation]\label{lem:read}
The read equation has exactly the possibilities in Table~\ref{tab:read}.
A sequence of reads has nonincreasing states in the ordinary ordering
of bits, so it has at most one decrease from one to zero. Such a decrease
requires a nonzero input. We call this decrease a \emph{drop}.
If the input is zero, the state is unchanged
and the output is zero.
\end{lemma}
\begin{proof}
Substitution of the four possible state pairs into \eqref{eq:read} gives
the table. The assertions follow directly from its four rows.
\end{proof}

\begin{table}[H]
\centering
\begin{tabular}{@{}ccll@{}}
\toprule
Before & After & Necessary and sufficient condition & Effect\\
\midrule
\(0\)&\(0\)&\(y=0\), by \eqref{eq:read} & output is zero\\
\(1\)&\(1\)&\(y=H\), by \eqref{eq:read} & output is the input\\
\(0\)&\(1\)&no solution & increase is forbidden\\
\(1\)&\(0\)&\(H=1\), by \eqref{eq:read}; \(y\) arbitrary & decrease is allowed\\
\bottomrule
\end{tabular}
\caption{The complete behavior of a quadratic read. The last row is a
drop. Zero input permits neither a drop nor a nonzero output.}
\label{tab:read}
\end{table}

For a constant state \(t_i\), the read gives
\[
                             y=t_iH,
\]
by the first two rows of the table. The last row is the only departure
from multiplication by a selector bit. The proof first bounds the number
of such departures and then excludes them altogether.

\subsection{Evaluating formulas with linear read inputs}

For a Boolean formula \(E\) on the selector bits, push negations to the
leaves. For a two-terminal labeled directed acyclic graph, its
\emph{path polynomial} is the sum, over all source-to-sink paths, of the
products of their arc labels. We construct such a graph whose path
polynomial is the value of \(E\) over \(\F\). A literal or constant is one
labeled arc. Multiplication uses series composition and addition uses
parallel composition, starting from disjoint constituent graphs. For an
OR gate with input bits \(a,b\), use
\[
                         a\lor b=1+(1+a)(1+b),
\]
which agrees with OR on binary inputs by its truth table. Each operand
occurs once on the right, so the construction has size linear in the
formula size. All arc labels are constants, selector bits, or their
complements. Distinct source and sink vertices can be retained even for
a constant formula.

Give the source a start value \(q\). Every later node receives the sum of
its incoming contributions. An arc labeled by \(t_i\), with tail value
\(H\), uses a fresh read of coordinate \(i\) and contributes \(y\). An arc
labeled by \(1+t_i\) uses a fresh read and contributes \(H+y\). An arc
labeled zero contributes zero, and one labeled one contributes its tail
value.

\begin{lemma}[Linear calculations and zero propagation]\label{lem:linear}
As formal expressions, every node value and every read input is a
homogeneous linear form in its start and earlier read outputs, computable
in polynomial time. For an assignment satisfying all read equations,
constant state sequences give final value \(qE(t)\); a zero start forces
every node value and read output to zero and forbids every drop in the
calculation.
\end{lemma}
\begin{proof}
In a topological order, each contribution is either a read output, the
sum of a read output and an already computed linear form, or a constant
multiple of that form. This proves the first assertion and gives an
algorithm using binary coefficient vectors. Constant-state reads
implement multiplication by the indicated labels, so induction at the
nodes gives the path polynomial times the start.

For the last assertion, begin with a zero start and induct in the same
topological order. A zero tail gives a zero read input; by
Lemma~\ref{lem:read}, its output is zero and it cannot drop. Constant
arcs also transmit zero. Every node remains zero. This argument does
not require agreement between different reads of any coordinate.
\end{proof}

\section{The quadratic system and its affine conditions}\label{sec:construction}

Apply Lemma~\ref{lem:cube}. Write
\(\mathcal E=\{1,\ldots,n,*\}\) for the event index set, where the last
index denotes the mark. Give event \(e\) a start variable \(q_e\).
Concatenate \(n+1\) copies of the calculation of \(E_e\), feeding the
output of one copy into the start of the next, and call the final output
\(u_e\). These copies are its \emph{rounds}. Node values, intermediate
round starts, and final outputs are represented by the linear forms
of Lemma~\ref{lem:linear}; they are not additional variables.

Order all read occurrences globally by round, then by event, then by a
topological order in that event calculation. For each coordinate, retain
the induced order of its reads. These are the \emph{ordinary reads}.
The calculation for direction \(i\) never reads coordinate \(i\), since
its formula does not use that coordinate.

\paragraph{Two extra coordinates.}
Introduce a vector \(\lambda\in\F^2\). For each direction \(i\), choose
a nonzero row \(\ell_i\) distinct from \(d_i^\top\). Choose these rows to
span the two-dimensional dual space: each direction permits two choices,
and there are at least two directions. The spanning choice lets us recover
\(\lambda\) from the affine matrix entries in Section~\ref{sec:directed}.
Before the ordinary reads of
coordinate \(i\), place a read with input \(\ell_i\lambda\); place another
with the same input after them. Call these its \emph{outside reads}, and
denote their outputs by \(a_i,b_i\), respectively. Outside outputs are
not used by any event calculation.

Let \(r_i\) be the total number of reads of coordinate \(i\), including
its two outside reads, and introduce states
\(p_{i,0},\ldots,p_{i,r_i}\). Every read imposes \eqref{eq:read}, using
its consecutive states. Define the total read count by
\[
                            m=\sum_{i=1}^{n}r_i.
\]
This count is the number of quadratic read equations.

\paragraph{Affine conditions.}
For each event \(e\), let \(d_e\) denote its color and define
\begin{equation}\label{eq:Q}
                           Q_e=q_e+d_e^\top\lambda.
\end{equation}
The added inner product couples the event's start to the two extra coordinates. An event is \emph{active} when its \(Q_e\)
value is one. Impose the following conditions:
\begin{align}
                   Q_e&=u_e
                      &&(e\in\mathcal E),\label{eq:feedback}\\
         p_{i,0}+p_{i,r_i}&=Q_i
                      &&(i\in\{1,\ldots,n\}),\label{eq:ends}\\
             \sum_{e\in\mathcal E}Q_e
                      &=1+\sum_{i=1}^{n}(a_i+b_i).\label{eq:sum}
\end{align}
The first line couples an event's start to its final output through its
color. The second prescribes whether its coordinate has a drop: by
monotonicity, distinct endpoints are equivalent to exactly one drop.
The third couples the parity of the active events to the outside reads.
All three lines are affine conditions, since Lemma~\ref{lem:linear}
makes every final output linear in the starts and formal ordinary read
outputs. There is no endpoint condition for the mark.

\begin{lemma}[A common selector in one round]\label{lem:round}
At every solution, an event with final output one has start one.
Moreover, there is a selector \(t\in\F^n\) at which every such event
occurs. If there is no ordinary drop anywhere, all calculations use a
common selector \(t\), and
\begin{equation}\label{eq:constant-evaluation}
                            u_e=q_eE_e(t)
                            \qquad(e\in\mathcal E),
\end{equation}
because repeated multiplication by a binary value has the same effect
as one multiplication.
\end{lemma}
\begin{proof}
A zero at the start of any round propagates to its finish by
Lemma~\ref{lem:linear}, and therefore to the finish of every later round.
Thus a final one requires a one at the start and finish of every round,
including the initial start.

Each coordinate has at most one drop, so there are at most \(n\) drops.
The \(n+1\) globally ordered rounds include one with no ordinary drop in
any event calculation; Figure~\ref{fig:common-round} illustrates this
counting argument. During that round, all reads of a coordinate use
one state; an unused coordinate can be set arbitrarily. These states
define one common selector for every event. An event with final output
one has both its input and output equal to one in this round, so its
formula is true at this selector.

If no ordinary read has a drop, the common states apply to every round.
The constant-state conclusion of Lemma~\ref{lem:linear} and the
idempotence of a binary formula value then give
\eqref{eq:constant-evaluation}.
\end{proof}

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1.25cm,y=0.9cm,>=Stealth,
 every node/.style={font=\small}]
\fill[blue!7] (2,-0.45) rectangle (4,2.85);
\foreach \x/\r in {1/1,3/2,5/3,7/4}
  {\node at (\x,3.15) {round \r};}
\foreach \x in {2,4,6}
  {\draw[densely dashed,gray] (\x,-0.4)--(\x,2.8);}
\node[anchor=east] at (-0.2,2.25) {coordinate 1};
\node[anchor=east] at (-0.2,1.15) {coordinate 2};
\node[anchor=east] at (-0.2,0.05) {coordinate 3};
\draw[thick,->] (0,2.4)--(1.1,2.4)--(1.1,2.05)--(8,2.05);
\draw[thick,->] (0,1.3)--(4.6,1.3)--(4.6,0.95)--(8,0.95);
\draw[thick,->] (0,0.2)--(6.5,0.2)--(6.5,-0.15)--(8,-0.15);
\foreach \x/\y in {1.1/2.225,4.6/1.125,6.5/0.025}
  {\fill (\x,\y) circle[radius=1.7pt];}
\node[above] at (0.4,2.4) {1};
\node[above] at (7.5,2.05) {0};
\node[above] at (0.4,1.3) {1};
\node[above] at (7.5,0.95) {0};
\node[above] at (0.4,0.2) {1};
\node[above] at (7.5,-0.15) {0};
\node[blue!50!black] at (3,-0.85) {no drop in this round};
\end{tikzpicture}
\caption{A common selector from globally ordered rounds. In this schematic
with three coordinates and four rounds, each state sequence has at most
one drop, shown by a dot. The second round has none. Every event
calculation in that round therefore sees the first coordinate at zero
and the other two at one. In general, one more round than the number
of coordinates guarantees a round without a drop.}
\label{fig:common-round}
\end{figure}

\section{Every solution encodes one marked point}\label{sec:correctness}

We first show that the two extra coordinates vanish in every solution.
We then identify
the unique active event.

\begin{lemma}[Eliminating the two extra coordinates]\label{lem:lambda}
At every solution of the read equations and affine conditions, the two
extra coordinates vanish.
\end{lemma}
\begin{proof}
By feedback and Lemma~\ref{lem:round}, every active event has final output
and start both one. Hence
\[
                           d_e^\top\lambda=0
                           \quad\text{at every active event},
\]
by the definition of \(Q_e\). There is at least one active event.
Otherwise, the endpoint conditions and monotonicity forbid every drop.
The two outside reads of each coordinate then have equal state and input,
hence equal outputs, contradicting \eqref{eq:sum}.

Suppose that \(\lambda\) is nonzero. Exactly one nonzero color is
orthogonal to it. At a common selector from Lemma~\ref{lem:round}, there
are at most two events, of distinct colors. All active events occur at
that selector and have the unique orthogonal color. Thus there is
exactly one active event.

First suppose that no ordinary read has a drop. At a common selector,
every true event satisfies
\[
                              u_e=q_e,
\]
by \eqref{eq:constant-evaluation} and its true formula value. Feedback
therefore makes its color orthogonal to \(\lambda\), even if its start
is zero. At least one event is true because an active event exists.
Lemma~\ref{lem:cube} supplies exactly two true events of distinct colors.
Their colors are independent, so both cannot annihilate a nonzero
two-dimensional vector.

It remains to consider an ordinary drop. By the endpoint conditions,
the unique active event must then be a direction \(i\), and only this
coordinate can drop. Since its unique drop is ordinary, its first outside
read has both states one and its last outside read has both states zero.
The color \(d_i\) is orthogonal to \(\lambda\), while the distinct nonzero
row \(\ell_i\) is not. Consequently,
\[
                        a_i=1,\qquad b_i=0,
\]
where the first equality follows from the state-one read with input one,
and the second from the state-zero read. Every other coordinate has
equal outside outputs because it has no drop. The active-event sum on
the left of \eqref{eq:sum} is one, whereas the right side is zero: its
outside-output sum is one and the field has characteristic two. This
contradiction excludes the last case.
\end{proof}

\begin{lemma}[The mark is the unique active event]\label{lem:mark}
At every solution, only the mark is active. All coordinate state
sequences are constant, and the resulting selector is marked.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:lambda}, every outside read has zero input. Its output
is therefore zero and it cannot drop. Equation~\ref{eq:sum} now makes
the number of active events odd. The common-selector lemma bounds that
number by two, so exactly one event is active. Also,
\[
                              q_e=Q_e
                              \qquad(e\in\mathcal E),
\]
by \eqref{eq:Q} and the vanishing of \(\lambda\).

Suppose that the active event is a direction \(i\). Its own calculation
does not read coordinate \(i\). Every other calculation starts at zero,
so Lemma~\ref{lem:linear} makes all of its read inputs zero. Hence every
ordinary read of coordinate \(i\) has zero input; its outside reads do
as well. None can drop, contrary to its endpoint condition. The active
event is therefore the mark.

All directional endpoint values now agree, so monotonicity makes every
coordinate sequence constant. Since the mark has final output one, its
formula is true at the resulting selector.
\end{proof}

\begin{lemma}[Exact solution correspondence]\label{lem:bijection}
The solutions of the read equations and affine conditions are in
polynomial-time bijection with the marked selectors, and hence with the
leaves of the input graph.
\end{lemma}
\begin{proof}
Given a marked selector, set \(\lambda\) to zero, the mark start to one,
and all other starts to zero. Use the selector's \(i\)-th bit as every
state of coordinate \(i\). Evaluate all read outputs in their prescribed
order. Constant-state evaluation and the true mark formula verify
feedback. All directional starts and endpoint differences are zero.
All outside outputs vanish, and the mark is the sole nonzero term in
the active-event sum. Thus every affine condition and read equation
holds.

Conversely, Lemmas~\ref{lem:lambda} and~\ref{lem:mark} force precisely
these starts, extra coordinates, and constant states at any solution.
Once the selector is fixed, the read table and topological order uniquely
determine every output. Thus the two maps are inverse. The cube
construction gives one marked representative per input leaf and an
explicit decoder reading its port name. The correspondence includes the
supplied leaf, so a different system solution cannot decode to that leaf.
\end{proof}

\section{Exactly one variable beyond the degree bound}\label{sec:dimension}

We eliminate the affine conditions before writing the output
\(\Chevalley\) instance. Counting equations alone would not establish the
required number of variables; we prove the rank by an explicit
triangular elimination.

\begin{lemma}[Affine parametrization]\label{lem:dimension}
The affine conditions \eqref{eq:feedback}--\eqref{eq:sum} define an
affine space of dimension \(2m+1\). An affine bijection from
\(\F^{2m+1}\) to this space, together with its inverse, is computable in
polynomial time.
\end{lemma}
\begin{proof}
Before elimination there are \(m\) read outputs, \(m+n\) states,
\(n+1\) event starts, and two coordinates of \(\lambda\).
We first establish a property of each final-output linear form \(u_e\).
Set all \emph{formal ordinary read outputs} to zero, without imposing
their read equations. In the resulting linear calculation, an arc
labeled by a positive selector bit transmits zero; one labeled by its
complement transmits its tail value. This is exactly evaluation at the
origin. Every event formula vanishes there by Lemma~\ref{lem:cube}.
Thus the final value is zero for either value of its start. It follows
that \(u_e\) contains only ordinary read-output variables: it contains
no start, state, outside output, or coordinate of \(\lambda\).

We may now perform the following eliminations in order:
\begin{enumerate}
\item Eliminate every event start by
\[
                           q_e=u_e+d_e^\top\lambda,
\]
which is feedback after substituting \eqref{eq:Q}. The right side
contains no event start.
\item Eliminate every initial state by
\[
                           p_{i,0}=p_{i,r_i}+u_i,
\]
which follows from the endpoint condition and feedback. The right side
contains no initial state.
\item Eliminate one outside output, say the first coordinate's initial
outside output, by
\[
             a_1=1+\sum_{e\in\mathcal E}u_e+b_1+
                         \sum_{i=2}^{n}(a_i+b_i),
\]
which is \eqref{eq:sum} after feedback. No final-output form contains
this or any other outside output.
\end{enumerate}
Each eliminated variable has coefficient one in its defining equation
and is absent from the right side after the preceding eliminations.
The remaining independent coordinates are \(m\) noninitial states,
\(m-1\) read outputs, and the two coordinates of \(\lambda\). Their
number is
\[
                         m+(m-1)+2=2m+1,
\]
where the left side counts these three disjoint families. Arbitrary
values of these coordinates uniquely determine all eliminated variables.
Binary linear algebra computes the affine maps in polynomial time.
\end{proof}

\begin{algorithm}[t]
\caption{Reduction to explicit quadratic Chevalley}\label{alg:reduction}
\begin{algorithmic}[1]
\Require A succinct graph of maximum degree two and a supplied leaf \(v^0\).
\Ensure Explicit quadratics and a supplied common zero, with inverse
encodings of all leaves and all common zeros.
\State Construct the colored cube and its event formulas
       by Lemma~\ref{lem:cube}.
\State Replace each formula by its acyclic path calculation;
       concatenate \(n+1\) rounds and order all ordinary reads.
\State Add the two coordinates of \(\lambda\), the outside reads, and
       the affine conditions \eqref{eq:feedback}--\eqref{eq:sum}.
\State Parametrize the affine conditions by \(2m+1\) free coordinates
       using Lemma~\ref{lem:dimension}.
\State Substitute in the \(m\) read equations, expand the quadratics,
       and translate the encoding of \(v^0\) to the origin.
\State \textbf{Decode:} undo the translation and apply the affine
       parametrization to reconstruct the original variables; read the
       constant state of each cube coordinate and decode its marked
       representative to an input leaf.
\end{algorithmic}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Membership follows from Lemma~\ref{lem:membership}. For hardness,
construct the cube representation, calculations, reads, and affine
conditions as above. Apply Lemma~\ref{lem:dimension} and substitute its
affine parametrization into the \(m\) read equations. Each resulting
equation is still a sum of two products of affine forms, equated to one.
The sum of their degrees is at most \(2m\), strictly less than their
\(2m+1\) variables. Thus these are ordinary Chevalley instances under
the degree-sum condition.

All stages have polynomial size. There are polynomially many cube
coordinates, each event has a polynomial-size formula, and each formula
is repeated a polynomial number of times. All linear forms can be
constructed by addition of binary coefficient vectors. Expanding a
product of affine forms in \(2m+1\) variables gives quadratically many
terms, so all \(m\) equations have a polynomial-size explicit monomial
description. Only the final quadratic equations are expanded.

By Lemma~\ref{lem:bijection}, all common zeros correspond bijectively
to the input leaves. Encode the supplied leaf and compute its free
coordinates. An affine translation sending this known solution to the
origin preserves the determinant form, degree bound, and bijection.
The encoder and decoder remain polynomial time. Algorithm~\ref{alg:reduction}
summarizes the construction and the decoder.
\end{proof}

The two coordinates of \(\lambda\) have a specific role in this count.
Without them, the same construction would have only \(2m-1\) remaining
coordinates. They supply the two additional dimensions needed to enter
the strict Chevalley range. The colors and outside reads force both
coordinates to vanish at solutions while retaining them as independent
coordinates of the affine space on which the quadratics are defined.

\section{A primal-or-dual directed search problem}\label{sec:directed}

The determinant representation in Theorem~\ref{thm:main} also gives a directed search problem with an additional class of outputs. We first state this problem for arbitrary affine subspaces of the appropriate dimension. Its proof combines a local Fourier identity with the parity certificate from Section~\ref{sec:membership}.

Let \(M=\F^{2\times2}\), the vector space of two-by-two binary matrices, and write \(D(X)=\det X\) for the determinant of a block. Its polar form is
\[
 B_0(X,Y)=D(X+Y)+D(X)+D(Y).
\]
This definition makes \(B_0\) a bilinear form: in the four matrix coordinates it pairs each entry with the opposite entry. In particular, it is nondegenerate. On the block space \(V=M^m\), whose coordinates are the \(m\) matrix blocks, let \(B\) be the sum of the \(m\) forms \(B_0\). For a linear subspace \(L\subseteq V\), write \(L^\perp\) for its orthogonal complement with respect to \(B\). Fix a tuple \(p\in V\) whose blocks are invertible. A displacement \(x\in V\) is \emph{feasible} if every block of \(p+x\) is invertible. Thus zero is a known feasible displacement.

\begin{proposition}\label{prop:primal-dual}
Let \(m\) be positive and even. Given a basis of a subspace \(L\subseteq M^m\) of dimension \(2m+1\) and a tuple \(p\) of invertible blocks, the following search problem belongs to \(\PPAD\): find a nonzero feasible displacement in \(L\) or in \(L^\perp\).
\end{proposition}

We use the following conversion from several specified sources to one. A directed graph is represented by polynomial-time predecessor and successor functions, and every vertex has indegree and outdegree at most one. An endpoint has exactly one incident directed edge; isolated vertices are not outputs.

\begin{lemma}[Conversion to one source]\label{lem:source-conversion}
Suppose a search instance supplies a polynomial-time involution \(I\) on \(s\)-bit strings, where \(s\ge1\) allows the shorter indices used below, with a known fixed point \(a_*\). Every other fixed point decodes in polynomial time to a valid answer. Suppose also that one can construct a directed graph with \(2^k\) designated sources, where \(k\) is polynomially bounded. The sources are indexed by all \(k\)-bit strings, their indices and names are computable in both directions, and designation can be tested in polynomial time. Assume every other endpoint decodes in polynomial time to a valid answer to the same search instance. Then the instance reduces to the usual single-source End-of-Line problem.
\end{lemma}

\begin{proof}
The case \(k=0\) already has one designated source, so consider positive \(k\). Let \(D_*\) be the fixed points of \(I\) other than \(a_*\), and let \(R\) contain the smaller endpoint of each transposition of \(I\). We use a \emph{signed set}, meaning a finite indexed family whose elements have signs in \(\{+1,-1\}\). Its signed cardinality is the sum of these signs.

Form a signed set \(C\) with positive elements indexed by \(R\) and one additional positive element \(\star\). Its negative elements are indexed by all \((s-1)\)-bit strings. Let \(c\) denote its signed cardinality and let \(d=|D_*|\), the number of non-designated fixed points. Then
\[
                         1=d+2c.
\]
This equality follows by decomposing the \(2^s\) strings into \(1+d\) fixed points and \(2|R|\) moved points, and using \(c=|R|+1-2^{s-1}\), the signed cardinality of the specified set. The construction never computes these cardinalities.

We give the equality a local directed realization. Make one positive port for each member of \(D_*\) and two tagged copies of each signed element of \(C\). The negative ports among the latter copies are indexed by all \(s\)-bit strings. Match the negative port with name \(a\) as follows. If \(a\) is a non-designated fixed point, match it to the positive port for that member of \(D_*\). If \(a\) is moved, match it to the copy of the smaller endpoint of its transposition whose tag specifies whether \(a\) is the smaller or larger endpoint. Match the port for \(a_*\) to the first copy of \(\star\). The second copy of \(\star\) is the only positive port not yet matched; join a new input port to it. All matching rules have polynomial-time inverses, since a transposition is recovered by applying \(I\).

Direct each matched edge from its negative port to its positive port, and direct the additional edge from the input to the remaining copy of \(\star\). The input is a source. A positive output port has an incoming edge, while a negative output port has an outgoing edge. For a negative copy of this construction, reverse every edge.

At each port indexed by one of the two copies of \(C\), substitute another copy of the construction, identifying its input with that port and choosing the orientation prescribed by the port's sign. Leave all ports belonging to \(D_*\) as endpoints. After \(j\) levels, the unresolved ports are indexed by a tuple of \(j\) signed elements of \(C\) and \(j\) copy bits. For a fixed tuple, all \(2^j\) ports have the same sign, namely the product of the tuple's signs. This description follows inductively because each substitution appends one signed element and one copy bit.

Stop after \(k\) levels. For each tuple of \(k\) elements of \(C\), attach a fresh copy of the assumed directed graph to its \(2^k\) unresolved ports, using the designated-source indices as the copy bits. Reverse that graph when the tuple has negative sign. At each identification one edge arrives and one departs, so the identified vertex is internal. The original input remains the only designated source. Every other endpoint either belongs to \(D_*\) or is an undesignated endpoint of an attached graph, and therefore supplies a valid answer.

A vertex name consists of a depth, a prefix of at most \(k\) signed elements with their copy bits, and one local vertex name. Moving between adjacent levels appends or removes one element. Validity, adjacency, and endpoint decoding are polynomial-time operations. Invalid names are isolated, and edge subdivision can separate coincident edges. Thus the construction has polynomial description length even though it uses exponentially many formal copies.
\end{proof}

\begin{lemma}[The local Fourier identity]\label{lem:local-fourier}
For an invertible block \(p_i\), define the integer-valued function
\[
 T_i(X)=\mathbf 1_{\{D(p_i+X)=1\}}-2\mathbf 1_{\{X=0\}}
 \qquad (X\in M).
\]
The function is \(-1\) at zero, \(+1\) at the other five feasible displacements, and zero elsewhere, by the definition of feasibility and the six invertible binary matrices. It satisfies
\[
 \sum_{X\in M}(-1)^{B_0(X,Y)}T_i(X)=-4T_i(Y)
 \qquad (Y\in M).
\]
The proof below derives this identity by expanding the determinant and applying character orthogonality. This unnormalized Fourier transform uses the nondegenerate polar pairing \(B_0\).
\end{lemma}

\begin{proof}
Put \(q_i(X)=D(p_i+X)+1\), so that the feasible displacements are precisely the zeros of \(q_i\). Since \(p_i\) is invertible, its determinant is one. Thus \(q_i(X)=D(X)+B_0(X,p_i)\), by the polar identity and cancellation of the two constant terms. The elementary quadratic sum is
\[
                  \sum_{X\in M}(-1)^{D(X)}=4.
\]
Writing \(x_{ab}\) for the entry of \(X\) in row \(a\) and column \(b\), we have \(D(X)=x_{11}x_{22}+x_{12}x_{21}\), by the two-by-two determinant formula in characteristic two. Summing each independent pair contributes a factor of two. Translation by \(p_i\), followed by translation by \(Y\), therefore gives
\[
 \sum_{X\in M}(-1)^{q_i(X)+B_0(X,Y)}
                  =-4(-1)^{q_i(Y)}.
\]
The first translation changes the quadratic sum to \(-4\) because \(D(p_i)=1\), by invertibility; the second extracts the factor \((-1)^{q_i(Y)}\), by the polar identity for \(q_i\).

The indicator of a zero of \(q_i\) is \((1+(-1)^{q_i})/2\). Substituting this expression into the definition of \(T_i\), applying the preceding signed sum, and using character orthogonality yields
\[
 \sum_X(-1)^{B_0(X,Y)}T_i(X)
       =8\mathbf 1_{\{Y=0\}}-2(-1)^{q_i(Y)}-2.
\]
The three terms respectively come from the constant half of the indicator, its quadratic half, and the subtraction of twice the point mass at zero. The right side is \(-4T_i(Y)\), by the same indicator formula, proving the identity.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:primal-dual}]
Set \(r=2m-1\), the codimension of \(L\), and define \(T(x)=\prod_{i=1}^mT_i(x_i)\), the product of the local weights over all blocks. Nondegeneracy of \(B\) gives \(\dim L^\perp=r\), since the ambient dimension is \(4m\). Summing the same expression in two orders gives
\[
 2^r\sum_{x\in L}T(x)
   =\sum_{\substack{x\in V\\ y\in L^\perp}}
          (-1)^{B(x,y)}T(x)
   =2^{2m}\sum_{y\in L^\perp}T(y).
\]
For the first equality, the inner character sum over \(L^\perp\) is \(2^r\) when \(x\in L\) and zero otherwise. For the second, apply Lemma~\ref{lem:local-fourier} to the \(m\) blocks; its factors multiply to \(2^{2m}\) because \(m\) is even. Also \(T(0)=1\), since each of its \(m\) local factors is \(-1\).

We next realize these equalities by a directed graph. A signed summand is represented by one port, with tagged copies for an integer multiplicity. After the two sides of a local identity are moved to one side, match positive and negative occurrences. Orient matching edges consistently. Identifying the opposite occurrences of a term in adjacent identities then gives one incoming and one outgoing edge. The unglued ports are exactly the outer signed sums.

For the first equality, fix an ordered basis \(z_1,\ldots,z_r\) of \(L^\perp\). At \(x\notin L\), choose its first basis vector with \(B(x,z_j)=1\), which selects a direction that reverses the character sign, and pair the summands indexed by \(y\) and \(y+z_j\). Such a vector exists by nondegeneracy, and translation reverses the character sign while leaving \(x\) fixed. The choice depends only on \(x\), so the operation is an involution. At \(x\in L\), the basis coordinates of \(y\) index the \(2^r\) copies of the corresponding outer term.

For the second equality, transform one block at a time, with \(y\) fixed. In a local identity from Lemma~\ref{lem:local-fourier}, move its right side to the left and list positive and negative occurrences in fixed orders. Match occurrences of equal rank. There are at most six nonzero summands on the transform side and four on the value side, so this matching and its inverse take constant time. Carry the unused block coordinates through each step and use two bits to index each factor of four. A vertex name needs only the current stage, these coordinates, and the copy indices.

The resulting outer ports represent the left and right sums with opposite signs. There are \(2^r\) zero ports on the left and \(2^{r+1}\) on the right. Identify left zero copy \(z\) with right zero copy \((z,0)\). The remaining copies \((z,1)\) can all be made sources by reversing the entire graph if necessary. They are indexed by \(r\) bits. Every other endpoint gives a nonzero feasible displacement in one of the two required subspaces.

It remains to supply the involution required by Lemma~\ref{lem:source-conversion}. Substitute a basis of \(L\) into the \(m\) equations requiring each block of \(p+x\) to have determinant one. They are explicit quadratic equations in \(2m+1\) coordinates and have the known zero \(x=0\), because all blocks of \(p\) are invertible. Apply the membership construction of Section~\ref{sec:membership}. Retain its second matching on valid names, and on invalid names exchange the side bit. This gives an involution on all names whose fixed points are exactly the canonical unmatched names, one for each common zero. The known zero supplies its designated fixed point. Every other fixed point decodes to a nonzero feasible displacement in \(L\), which is an allowed output. Lemma~\ref{lem:source-conversion}, with \(k=r\) to match the source-index length, completes the reduction.
\end{proof}

\paragraph{Applying the proposition to the main construction.}
A read equation \eqref{eq:read}, with adjacent states \(P,P'\), input \(H\), and output \(y\), requires the determinant of the block
\[
                     \begin{pmatrix}
                       P&1+P'\\
                       1+y&1+H+y
                     \end{pmatrix}
\]
to equal one; expanding the determinant gives exactly the left side of that equation. The affine parametrization from Lemma~\ref{lem:dimension} maps into the space of these blocks injectively. The entries recover every state, every output, and every read input. Two independent outside inputs recover \(\lambda\), after which the feedback equations recover the event starts. Hence the image has dimension \(2m+1\), the dimension of the original affine parametrization.

If necessary, insert one additional read with input identically zero and unused output. Lemma~\ref{lem:read} forces its output to zero and its adjacent states to agree, so this insertion preserves the solution bijection. It adds one read equation and two free affine coordinates, and makes \(m\) even. After this adjustment, let \(p\) be the block image of the supplied solution, and let \(L\) be the direction subspace of the affine image. The image is then \(p+L\), with the dimension and invertibility hypotheses of Proposition~\ref{prop:primal-dual}.

On these instances, a nonzero feasible displacement in \(L\) decodes to another leaf by Theorem~\ref{thm:main}. Proposition~\ref{prop:primal-dual} also permits a feasible displacement in \(L^\perp\). The next section expresses this additional output directly in terms of five vectors per group.

\section{Five vectors per group}\label{sec:five}

Consider \(m\) groups of five indexed vectors in \(\F^{2m-1}\), with the vectors in each group summing to zero. A \emph{selection} chooses at most one indexed vector from each group. The empty selection has sum zero and is excluded as an answer. Positions remain distinct even if their vectors coincide.

\begin{theorem}\label{thm:five}
Finding a nonempty selection with sum zero is \(\PPA\)-complete. Hardness holds when \(m\) is even and the vectors together span \(\F^{2m-1}\).

For even \(m\), the problem belongs to \(\PPAD\) if one also permits a nonzero linear functional that takes value one on either zero or four of the five indexed vectors in every group.
\end{theorem}

We first describe the local geometry that relates a group of five vectors to one determinant equation.

\begin{lemma}[The six feasible local displacements]\label{lem:six-displacements}
Fix an invertible matrix \(p\in M\). The feasible displacements form a set \(\{0,b_1,\ldots,b_5\}\). The five nonzero elements sum to zero, and any four form a basis of \(M\). Moreover, distinct nonzero feasible displacements satisfy \(B_0(b_i,b_j)=1\), as the absence of a feasible affine plane will show.
\end{lemma}

\begin{proof}
An invertible binary matrix has a nonzero first column and a different nonzero second column. There are three choices for the first column and two for the second, giving six matrices. Their sum is zero because each nonzero column occurs twice in each column position. Translating all six matrices by \(p\) preserves their sum, since the translation is added an even number of times. Removing the zero displacement therefore gives the asserted five-term relation.

There is no affine plane consisting of four invertible matrices. To prove this, suppose such a plane exists and translate one of its points \(p\) to zero. Its direction is a two-dimensional subspace \(U\) on which the quadratic form \(q(X)=D(p+X)+1\) vanishes. The polar form of \(q\) is \(B_0\), so \(U\) is totally isotropic. Thus \(U=U^\perp\), since total isotropy gives inclusion and nondegeneracy makes both dimensions two.

On \(U\), every term \((-1)^{q(X)}\) is positive. On a different coset \(z+U\), choose \(u\in U\) with \(B_0(z,u)=1\), which exists because \(z\notin U^\perp\). Translation by \(u\) reverses the sign throughout that coset: the value of \(q(u)\) is zero and the polar contribution from \(U\) vanishes. Thus the sum over each other coset is zero. This would give
\[
                         \sum_{X\in M}(-1)^{q(X)}=4.
\]
The four terms from \(U\) account for this value. On the other hand, \(q\) vanishes at the six feasible displacements and is one at the other ten points, so the same sum is \(-4\). This contradiction excludes the affine plane.

No three of the five nonzero displacements can sum to zero, since they would form such a plane together with zero. No four can sum to zero, since their sum is the remaining nonzero displacement by the five-term relation. A one- or two-term dependence is excluded by nonzeroness and distinctness. Hence every four are independent.

Finally take distinct nonzero feasible displacements \(u,w\). If \(B_0(u,w)\) were zero, the polar identity would give \(q(u+w)=0\), since both \(q(u)\) and \(q(w)\) vanish. The points \(0,u,w,u+w\) would then be a forbidden plane. Therefore \(B_0(u,w)=1\), since the only other binary value would create a forbidden affine plane.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:five}]
For hardness, take the affine block space \(p+L\) obtained from the main reduction, with the parity adjustment from Section~\ref{sec:directed}. Gaussian elimination constructs a surjection
\[
                         A:M^m\longrightarrow\F^{2m-1},
                         \qquad \ker A=L.
\]
The target dimension is the codimension of \(L\), because \(M^m\) has dimension \(4m\) and \(L\) has dimension \(2m+1\). For each block, apply \(A\) to its five nonzero feasible displacements, each supported only in that block. Lemma~\ref{lem:six-displacements} gives a zero sum within every group. The group vectors together span the target, since the local displacements span their blocks and \(A\) is onto.

A selection specifies a block displacement by choosing the indicated local symbol, or zero when that group is omitted. Its vector sum is \(A(x)\), by linearity. Consequently a selection has sum zero exactly when its displacement belongs to \(L\). A nonempty selection gives a nonzero displacement, and every feasible nonzero displacement in \(L\) determines exactly one such indexed selection. These maps are inverse even when some images under \(A\) coincide. Theorem~\ref{thm:main} now proves the stated hardness.

For membership, fix the same invertible matrix in each block, and enumerate its five nonzero feasible displacements. Given one group of prescribed vectors, map any four of the local displacements to the first four vectors. The basis assertion in Lemma~\ref{lem:six-displacements} defines this linear map uniquely, and the five-term relation sends the fifth displacement to the fifth prescribed vector. Combining the block maps gives a map \(A\) with target \(\F^{2m-1}\). Its kernel has dimension at least \(2m+1\), because its rank is at most \(2m-1\).

Substitute a basis of \(\ker A\) into the \(m\) determinant equations. These are quadratic equations with a known zero and with degree sum strictly below the number of variables. The membership proof in Section~\ref{sec:membership} applies. Every different zero specifies a nonempty selection, by the same local correspondence. This proves membership in \(\PPA\).

For the directed variant, first check the rank of \(A\). If it is not onto, elimination finds a nonzero functional annihilating its image. This functional takes value zero on all group vectors and is already an allowed output. Otherwise put \(L=\ker A\), the subspace encoding zero-sum selections, and apply Proposition~\ref{prop:primal-dual}. Its primal output gives a nonempty selection as above.

For a dual output \(y\in L^\perp\), there is a unique functional \(v\) on the target such that
\[
                         B(y,x)=v(Ax)
                         \qquad\text{for every }x\in M^m.
\]
Indeed, the functional \(B(y,\cdot)\) vanishes on \(\ker A\), so it factors through the surjection \(A\); surjectivity gives uniqueness. Nondegeneracy of \(B\) shows that \(v\) is nonzero when \(y\) is nonzero.

In a block where \(y_i=0\), the functional takes value zero on all five local displacements. In a block where \(y_i\) is a nonzero feasible displacement, it pairs to zero with itself because the polar form is alternating, and to one with the other four displacements by Lemma~\ref{lem:six-displacements}. Thus the induced functional has the required four-or-zero property in each group.

Conversely, the five patterns with four ones are realized by the five nonzero feasible local displacements, and the all-zero pattern is realized by zero. The local displacements span \(M\), so a functional with any of these patterns determines its representing block uniquely. This proves that the permitted functional outputs describe precisely the dual feasible displacements.
\end{proof}

\paragraph{Eliminating one affected group.}
Suppose a returned functional takes value one in exactly one group. Let \(a\) be that group's unique vector on which the functional is zero. If \(a=0\), selecting it is already an answer. Otherwise all vectors in the remaining groups lie in the kernel of the functional. Discard the affected group and pass to the quotient of that kernel by the span of \(a\). The quotient has dimension \(2m-3\): the nonzero functional removes one dimension from \(\F^{2m-1}\), and the nonzero vector \(a\) removes a second. This is the required ambient dimension for \(m-1\) groups. A nonempty zero-sum selection in the quotient lifts to a sum of either zero or \(a\); in the latter case, adding \(a\) from the discarded group gives an answer to the original instance.

The corresponding calculation explains the limitation when several groups are affected. Suppose there are \(k\) such groups, and let \(a_1,\ldots,a_k\) be their respective surviving vectors. A nontrivial dependence among these vectors directly gives an allowed selection. If they are independent, quotienting the functional's kernel by their span leaves dimension
\[
                         2m-2-k
                         =\bigl(2(m-k)-1\bigr)+(k-1).
\]
The left expression subtracts one dimension for the functional and \(k\) for the independent vectors. The right expression compares the result with the ambient dimension required for the \(m-k\) remaining groups. The excess is \(k-1\), so the one-group argument does not give the same reduction in general.

The full-rank even instances in Theorem~\ref{thm:five} are already \(\PPA\)-hard. A directed reduction that always returns a zero-sum selection on these instances would therefore prove \(\PPA=\PPAD\), by \(\PPA\)-hardness and the inclusion of \(\PPAD\) in \(\PPA\) obtained by subdividing directed edges and then forgetting their directions. The functional alternative is the additional output supplied by the present Fourier argument.

\section{The support of independently weighted Fourier sums}\label{sec:weights}

We next consider whether changing the six local weights can make most functional terms vanish. The \emph{support} of a function is the set of inputs on which it is nonzero. Write \(r=2m-1\) for the ambient dimension, put \(a_{i0}=0\) for the empty choice in group \(i\), and let \(a_{i1},\ldots,a_{i5}\) be its five indexed vectors. For complex weights \(w_{ij}\), define
\[
 F_i(v)=\sum_{j=0}^5w_{ij}(-1)^{v(a_{ij})},
 \qquad
 F(v)=\prod_{i=1}^mF_i(v),
 \qquad v\in(\F^r)^*.
\]
The first expression is the local character sum for one group; the second assigns independent weights to all group choices. Character orthogonality gives
\[
 \sum_{v\in(\F^r)^*}F(v)
   =2^r
     \sum_{\substack{j_1,\ldots,j_m\in\{0,\ldots,5\}\\
                     \sum_i a_{i j_i}=0}}
                       \prod_{i=1}^m w_{i j_i}.
\]
To obtain the equality, expand the product and sum the character of each selected vector sum. That character sum is \(2^r\) at zero and vanishes at every nonzero vector.

With weight \(-1\) for the empty choice and \(+1\) for the other choices, a local Fourier term is nonzero precisely when the functional is one on zero or four of the five vectors. Indeed, the number of ones is even because the vectors sum to zero, and the local sum is four minus twice that number. These are the weights used in the directed construction.

\begin{samepage}
\begin{theorem}\label{thm:weights}
For every sufficiently large \(m\), there is a full-rank five-vector instance such that, simultaneously for every choice of complex weights, either \(F\) vanishes identically or
\[
              |\{v\in(\F^{2m-1})^*:F(v)\ne0\}|
                         \ge 2^{m/100-1}.
\]
The proof obtains this bound from local support sets and a single linear map meeting all their products. Thus the same instance has the asserted bound even when the weights are chosen after the instance is known.
\end{theorem}
\end{samepage}

The theorem concerns vanishing of individual Fourier terms. Its proof does not impose restrictions on cancellation among nonzero terms or on other directed reductions. We establish it by finding a small finite family of sets contained in every nonempty local support, and then constructing one linear map that meets every product of those sets many times.

\subsection{A common space for the local evaluations}

Let \(E\subseteq\F^6\) be the subspace of even-weight vectors, and let
\[
                         G=E/\langle(1,1,1,1,1,1)\rangle.
\]
The numerator has dimension five and the quotient removes one dimension, so \(G\) is a four-dimensional binary space. Its fifteen nonzero elements are the classes \([ij]\) of the two-element subsets of \(\{0,\ldots,5\}\). A four-element subset represents the same class as its complementary pair. The dot product on \(E\) descends to a nondegenerate bilinear pairing on \(G\), since its radical on \(E\) is exactly the all-ones line. Two pair classes have pairing one precisely when their pairs meet in exactly one position.

In a five-vector group, the evaluation pattern
\[
                     (0,v(a_{i1}),\ldots,v(a_{i5}))
\]
has even weight, because the five vectors sum to zero. It is the unique representative of its class in \(G\) whose zeroth coordinate is zero: adding the all-ones vector changes that coordinate. Conversely, a linear map from a functional space into \(G\) determines a group of five vectors by taking these representatives and reading their five coordinates as linear functionals. The sum condition follows from even weight.

For local weights \(w_0,\ldots,w_5\), the vanishing of their character sum is well defined on \(G\). Complementing a representative negates the sum, so it does not change its zero set. We call the set where the local sum does not vanish its \emph{support} in \(G\).

\begin{lemma}[Local support sets]\label{lem:local-support}
Suppose \(W=\sum_{j=0}^5w_j\) is nonzero. The local support contains a set \(B\) of one of the following forms:
\begin{enumerate}
\item a linear hyperplane of \(G\);
\item zero together with the pair classes of a five-edge star;
\item zero together with the pair classes of a complete bipartite graph with parts of size three;
\item zero together with the pair classes of a complete graph on five positions.
\end{enumerate}
All these sets contain zero.
\end{lemma}

\begin{proof}
Define \(s_j=w_j-W/4\), subtracting the same offset from all six weights. The class \([ij]\) is absent from the support precisely when
\[
                          s_i+s_j=0.
\]
Indeed, its local sum is \(W-2(w_i+w_j)\), or the negative of this expression for the complementary representative, and substitution of the \(s_j\) makes its vanishing equivalent to the displayed condition. Moreover,
\[
                          \sum_{j=0}^5s_j=-W/2\ne0.
\]
The equality subtracts six copies of \(W/4\) from \(W\), and nonzeroness follows from the hypothesis.

Make a graph on the six positions whose edges are the absent pairs. The zero-valued \(s_j\)'s form a clique. For each nonzero value, the edges between its occurrences and occurrences of its negative form a complete bipartite component; vertices without an opposite value are isolated.

If this graph has an isolated vertex, all five incident pairs lie in the support, giving a star. Assume henceforth that there is no isolate. Every nonzero component is then bipartite, and at least one such component is unbalanced, because balanced opposite-value components have total \(s\)-sum zero.

Consider first the zero-valued positions. One such position would be isolated. With three such positions, every cross-pair between the three zero and three nonzero positions belongs to the support, giving the required complete bipartite graph. With two zero positions, the other four positions must form an unbalanced component with parts of sizes one and three; all alternatives without isolates are balanced and would give total sum zero. Place its singleton and one zero position in a part of size two, and the remaining positions in a part of size four. Every missing edge crosses this partition. Four or more zero positions are impossible under the present assumptions: four leave either an isolate or a balanced pair, five leave an isolate, and six give total sum zero.

It remains to consider no zero positions. If the missing graph is connected, its two part sizes are one and five or two and four; the remaining possibility, three and three, is balanced. In the first case, every pair on the five-element part belongs to the support. In the second, all missing edges already cross a two-by-four partition. If the missing graph is disconnected, an unbalanced component and the absence of isolates leave component sizes four and two, or three and three. In either case each component has a side of size one. Putting those two singleton sides together again places all missing edges across a two-by-four partition.

Whenever the missing edges cross such a partition, the support contains zero and all pairs internal to its two parts. These eight elements form the hyperplane orthogonal to the pair indexing the smaller part: the pairing is zero exactly when a pair meets that part in zero or two positions. This completes all cases.
\end{proof}

Let \(\mathcal H\) be the family of linear hyperplanes of \(G\), and let \(\mathcal N\) consist of the three types of sets in the last three clauses of Lemma~\ref{lem:local-support}. We need two properties of these finite families.

\begin{lemma}[Character bounds and polynomial witnesses]\label{lem:local-properties}
Each \(B\in\mathcal N\) has at least six elements and, for every nontrivial character \(\chi\) of \(G\), satisfies
\[
                       \left|\frac{1}{|B|}
                                     \sum_{x\in B}\chi(x)\right|
                                   \le\frac13.
\]
Counting the pairs on which each character is negative gives this uniform bound, as detailed below. Every \(B\in\mathcal H\cup\mathcal N\) contains the support of a binary polynomial equal to one at zero. Its degree is at most one for \(B\in\mathcal H\) and at most two for \(B\in\mathcal N\).
\end{lemma}

\begin{proof}
Represent a nontrivial character by a pair class, using the nondegenerate pairing on \(G\). The character is negative on a pair exactly when their intersection has size one. For a star, the number of negative edges is two or four. For the complete bipartite graph it is four or six, and for the complete graph on five positions it is again four or six. Adding the positive value at zero, the set sizes are respectively six, ten, and eleven. The corresponding largest absolute normalized sums are \(1/3\), \(1/5\), and \(3/11\), each at most \(1/3\).

A hyperplane has a degree-one indicator equal to one at zero. For a star, its five pair classes sum to zero and any four form a basis. Indeed, their representatives sum to the all-ones vector, and no proper nonempty subcollection sums to zero in the quotient. Lemma~\ref{lem:six-displacements} therefore identifies the star, together with zero, linearly with the feasible displacements of one block. The determinant indicator under this correspondence is the required quadratic polynomial.

For a complete bipartite graph with parts of size three, the omitted pairs are the two triangles within the parts. Each triangle consists of the nonzero points of a two-dimensional subspace, and these two subspaces are complementary because their nonzero elements are disjoint. Use coordinates \(u,v\in\F^2\) for this direct sum and put
\[
 Q(z_1,z_2)=z_1+z_2+z_1z_2,
 \qquad
 P(u,v)=1+Q(u)+Q(v).
\]
The first polynomial is one precisely at the three nonzero inputs. Consequently the second is one at the origin and at points where both \(u\) and \(v\) are nonzero. Its support is exactly the required set of ten elements, and its degree is at most two.

For the complete graph on five positions, the omitted pairs form a star. Choose four of those star elements as a basis, so that the fifth is their sum. In the resulting coordinates use
\[
                    P(x)=1+\sum_{j=1}^4x_j+x_1x_2.
\]
This polynomial is one at zero and vanishes at the four unit vectors and their sum: at a unit vector its constant and linear terms cancel, while at their sum the constant and quadratic terms cancel. Its support is therefore contained in the desired set, and its degree is at most two.
\end{proof}

\subsection{One linear map for all products}

\begin{lemma}\label{lem:simultaneous-products}
For every sufficiently large \(m\), with \(r=2m-1\), there is an injective linear map \(T:\F^r\to G^m\) such that every product \(\mathcal B=\prod_{i=1}^mB_i\), with \(B_i\in\mathcal H\cup\mathcal N\), has at least \(2^{m/100-1}\) preimages under \(T\).
\end{lemma}

\begin{proof}
Write \(k\) for the number of hyperplane factors in the product. We first handle products with many hyperplanes by a degree argument that holds for every linear map \(T\).

For each factor take the polynomial in Lemma~\ref{lem:local-properties}, compose it with the corresponding component of \(T\), and multiply. After multilinear reduction this is a binary polynomial \(P\) on \(\F^r\), equal to one at zero and supported on \(T^{-1}(\mathcal B)\). Its degree is at most \(2m-k\), since the \(k\) hyperplane factors contribute at most one each and the others at most two.

A nonzero multilinear polynomial of degree \(d\) in \(r\) variables has at least \(2^{r-d}\) nonzero evaluations. To see this, choose a degree-\(d\) monomial. Fixing the variables outside that monomial preserves its coefficient, because no monomial of greater degree is present. Each such fixing therefore leaves a nonzero function on the remaining variables and supplies at least one nonzero evaluation. Applying this observation to \(P\) gives, when \(k\ge m/100\),
\[
             |T^{-1}(\mathcal B)|
                 \ge 2^{r-d}
                 \ge 2^{k-1}
                 \ge 2^{m/100-1}.
\]
The first inequality uses containment of the polynomial support, the second uses its degree bound and \(r=2m-1\), and the third uses the assumed number of hyperplanes.

For the remaining products choose the \(r\) columns of \(T\) independently and uniformly from \(G^m\). Reserve the last \(b=100\) columns to provide independent shifts; this choice makes the final union bound tend to zero. Let \(T_0\) consist of the first \(r_0=r-b\) columns, the columns remaining after that reservation. For sufficiently large \(m\), this leaves a nonnegative number of first columns. For a fixed product and a uniform shift \(z\in G^m\), define
\[
 N(z)=|\{u\in\F^{r_0}:T_0u+z\in\mathcal B\}|,
 \qquad
 \mu=2^{r_0}\frac{|\mathcal B|}{16^m}.
\]
The first expression counts preimages in the shifted product. The second is the conditional mean of \(N(z)\) for every fixed \(T_0\), because each shifted point is uniform in \(G^m\). Since every local set has at least six elements,
\[
                           \mu\ge 2^{-b-1}(3/2)^m.
\]
This bound uses at least six choices per block and substitutes the chosen number of unreserved columns into the mean.

Let \(\widehat G\) be the character group of \(G\), and let \(1\) denote its trivial character. For \(\xi=(\xi_1,\ldots,\xi_m)\in\widehat G^m\), put
\[
                      \beta_i(\xi_i)
                       =\frac{1}{|B_i|}\sum_{x\in B_i}\xi_i(x).
\]
This is the average of the character over the local set. Expanding the product indicator in characters and summing over \(u\) gives the conditional relative variance
\[
 \frac{\operatorname{Var}_zN(z)}{\mu^2}
    =\sum_{\substack{\xi\ne1\\
                     \xi|_{\operatorname{im}T_0}=1}}
                            \prod_{i=1}^m|\beta_i(\xi_i)|^2.
\]
The sum over \(u\) kills every character that is nontrivial on the image of \(T_0\). Orthogonality over the uniform shift then removes the cross terms, and omission of the trivial character subtracts the squared mean. These two facts give the displayed formula.

For a non-hyperplane factor, bound the squared coefficient by one at the trivial character and by \(1/9\) at every other character, using Lemma~\ref{lem:local-properties}. For a hyperplane, its squared coefficient is exactly one at its two annihilating characters and zero elsewhere. Thus the resulting upper bound for the relative variance depends only on the positions and identities of the hyperplanes. Call these data a hyperplane pattern.

For a fixed pattern, every nontrivial character is trivial on all \(r_0\) independent columns with probability \(2^{-r_0}\). The expected upper bound is therefore at most
\[
       2^{-r_0}2^k(1+15/9)^{m-k}
                  \le 2^{b+1}(2/3)^m.
\]
The first expression sums the coefficient bounds over all characters: each hyperplane contributes two, and each other position contributes \(1+15/9\). Including the trivial character only enlarges the bound. For the inequality, substitution of \(r_0\) leaves the right side multiplied by \((3/4)^k\), a factor at most one.

The number of patterns with fewer than \(m/100\) hyperplanes is less than \(2^{0.13m}\) for sufficiently large \(m\). Indeed, it is at most the sum of \(\binom{m}{k}15^k\) over those \(k\), since \(G\) has fifteen hyperplanes. For positive \(k\), the bound \(\binom{m}{k}\le(em/k)^k\) follows from the product formula for the binomial coefficient and the factorial lower bound; the zero term contributes one. Together with the polynomial number of summands, this gives the stated exponent.

Markov's inequality and a union bound over these patterns show that the probability of any relative-variance bound exceeding \(2^{-0.3m}\) is at most
\[
                 2^{b+1}\,2^{0.43m}(2/3)^m=o(1).
\]
The exponent \(0.43m\) combines the \(0.13m\) pattern count with the \(0.3m\) reciprocal threshold. The expression tends to zero because \(\log_2(3/2)>0.43\), as follows already from the square of \(3/2\) being greater than two. Hence, with probability tending to one, the same \(T_0\) has relative variance at most \(2^{-0.3m}\) for every product with fewer than \(m/100\) hyperplanes.

Fix such a \(T_0\). Chebyshev's inequality gives
\[
              \Pr_z[N(z)<\mu/2]\le4\cdot2^{-0.3m}.
\]
The event implies deviation from the mean by more than \(\mu/2\), and the variance bound supplies the displayed probability. Each of the reserved \(b\) columns is an independent uniform shift. A fixed product therefore fails to have a successful shift among them with probability at most the \(b\)-th power of this bound.

There are at most \(2^{16m}\) products of subsets of \(G\), because \(G\) has sixteen elements. Using this upper bound on the number of products under consideration, a union bound gives total failure probability at most
\[
           2^{16m}\bigl(4\cdot2^{-0.3m}\bigr)^{100}
                             =2^{200-14m}=o(1).
\]
The equality substitutes the reserved-column count of one hundred; the final expression tends to zero because its exponent tends to minus infinity.

A successful shift from a reserved column supplies at least \(\mu/2\) preimages for the full map \(T\): set its reserved input bit to one and all other reserved bits to zero, and vary the first \(r_0\) bits among the inputs counted by \(N(z)\). The mean bound gives
\[
                   \mu/2\ge2^{-102}(3/2)^m
                                      >2^{m/100-1}
\]
for sufficiently large \(m\). The first inequality substitutes the chosen one hundred reserved columns. The second uses the larger exponential rate on the left, already greater than one half in base-two logarithms.

Return now to the joint sampling of all columns. The probability of a bad choice of \(T_0\) tends to zero, and, conditional on any good choice, the reserved-column failure probability also tends to zero by the preceding bound. The full map \(T\) is injective with probability tending to one under this same joint sampling: for any fixed nonzero input its image is uniform in the \(4m\)-dimensional codomain, so a union bound gives rank-failure probability less than \(2^{r-4m}\). This tends to zero because the codomain dimension exceeds the domain dimension by a quantity growing linearly with \(m\). The rank condition and all the product properties thus hold simultaneously with positive probability, proving existence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:weights}]
Identify the functional space with \(\F^r\), and choose the map \(T\) from Lemma~\ref{lem:simultaneous-products}. The local evaluation correspondence above turns its \(m\) components into \(m\) groups of five vectors. These vectors together span \(\F^r\): a functional annihilating all of them has zero image under \(T\), and hence is zero by injectivity.

Now choose any complex weights. If \(F\) is not identically zero, choose \(v_0\) with \(F(v_0)\ne0\), which exists by the failure of identical vanishing. Replace each weight \(w_{ij}\) by \(w_{ij}(-1)^{v_0(a_{ij})}\). The new product satisfies
\[
                              F'(v)=F(v+v_0).
\]
This equality follows by multiplying the two characters in every summand and using linearity of evaluation. Every new local sum is nonzero at the origin, since it equals the corresponding original local sum at \(v_0\).

Lemma~\ref{lem:local-support} now provides a set \(B_i\in\mathcal H\cup\mathcal N\) contained in each new local support. Every point of \(T^{-1}(\prod_iB_i)\) is consequently in the support of \(F'\). Lemma~\ref{lem:simultaneous-products} gives the required number of such points. Translation by \(v_0\) preserves the size of a support, so the same bound holds for \(F\). The map was chosen before the weights, which proves simultaneity.
\end{proof}

\section{Rigidity of bounded correlated signs}\label{sec:rigidity}

Independent weights give the product studied in Section~\ref{sec:weights}. We now allow the weight to depend jointly on all choices, while retaining the integer divisibility and magnitude bounds of the local Fourier identity.

Fix a positive integer \(m\). Choose a basis \(b_1,\ldots,b_4\) of \(\F^4\), let \(b_5\) be their sum, and put \(S=\{0,b_1,\ldots,b_5\}\). Lemma~\ref{lem:six-displacements} identifies this set with the six feasible displacements of one block. In particular, its elements sum to zero and no four distinct elements sum to zero. Every five-vector instance is the image of these symbols under a linear map from \((\F^4)^m\) to its ambient vector space.

On \((\F^4)^m\), use the sum of the standard four-coordinate dot products. For an integer weight \(W:S^m\to\mathbb Z\), define its full, unnormalized Fourier transform \(H\) by
\[
 H(y)=\sum_{x\in S^m}W(x)(-1)^{x\cdot y},
 \qquad y\in(\F^4)^m.
\]
The displayed sum evaluates every character against the integer weights, with no averaging factor. If \(A\) sends a word to the sum of its selected vectors, the Fourier values associated with instance functionals are the restriction of \(H\) to the row space of \(A\). Indeed, a target functional \(v\) evaluates a word as \(v(Ax)=x\cdot A^\top v\), by the definition of the transpose.

\begin{theorem}\label{thm:rigidity}
Suppose \(W(0)=1\), which fixes the normalization at the empty choice. Assume also that each weight belongs to \(\{0,1,-1\}\) and every ambient Fourier value belongs to \(\{0,4^m,-4^m\}\). Then \(W\) is a product of local sign functions. Each local factor has an odd number of negative values on \(S\).
\end{theorem}

The proof uses a minimum-support calculation and its equality case. For each \(a\in S\), let \(\chi_a\) be the character on \(\F^4\) defined by \(\chi_a(y)=(-1)^{a\cdot y}\). This is the character associated with \(a\) under the standard dot product. Let \(\mathcal C\) be the real span of these six functions. Its tensor power \(\mathcal C^{\otimes m}\) is the real span of products with one factor from \(\mathcal C\) in each of the \(m\) coordinates, viewed as functions on \((\F^4)^m\).

\begin{lemma}[Minimum support and tensor equality]\label{lem:tensor-support}
Every nonzero member of \(\mathcal C\) has at least six nonzero values. Every nonzero member of \(\mathcal C^{\otimes m}\), viewed as a function on \((\F^4)^m\), has at least \(6^m\) nonzero values. Equality in the latter bound implies that the function is a product of \(m\) one-coordinate members of \(\mathcal C\).
\end{lemma}

\begin{proof}
\begin{samepage}
Write \(f=\sum_{a\in S}c_a\chi_a\), its expansion in the six character functions, and put \(B_f=\sum_{a\in S}c_a^2\), the squared Euclidean norm of its coefficient vector. Under uniform expectation on \(\F^4\),
\[
 \mathbb Ef^2=B_f,
 \qquad
 \mathbb Ef^4=3B_f^2-2\sum_{a\in S}c_a^4
                            \le\frac83B_f^2.
\]
The first equality is character orthogonality. In the fourth moment, only paired indices contribute, since four distinct elements of \(S\) cannot sum to zero; counting these pairings gives the second equality. Finally, Cauchy--Schwarz on the six numbers \(c_a^2\) gives \(\sum_a c_a^4\ge B_f^2/6\), because the squared sum of six nonnegative numbers is at most six times their sum of squares. This gives the displayed inequality. Applying Cauchy--Schwarz to \(f^2\) on its support shows that its support fraction is at least \(3/8\). There are sixteen domain points, so this gives at least six nonzero values.
\end{samepage}

We prove the tensor assertion by induction on \(m\). For a nonzero function in the tensor space, fix all coordinates except the first at a choice giving a nonzero first-coordinate line. This line belongs to \(\mathcal C\), so at least six first-coordinate slices are nonzero. Every such slice belongs to \(\mathcal C^{\otimes(m-1)}\), and therefore has support at least \(6^{m-1}\) by induction. Summing their disjoint supports gives at least \(6^m\).

At equality exactly six slices are nonzero, and each has minimum support. Every nonzero first-coordinate line is supported on those same six indices: it is contained in them and must have at least six nonzero values. The subspace of \(\mathcal C\) supported on this fixed six-element set has dimension at most one. Otherwise two independent members could be combined to cancel one nonzero entry, leaving a nonzero member supported on at most five points, contrary to the local bound.

It follows that all first-coordinate lines are proportional to a single member of \(\mathcal C\). This factors off the first coordinate. The remaining factor is proportional to a nonzero slice, belongs to \(\mathcal C^{\otimes(m-1)}\), and has support \(6^{m-1}\). Apply the induction hypothesis to this factor to obtain the complete product.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rigidity}]
We first show that divisibility of the transform forces every coefficient to be odd. Each symbol of \(S\) can be isolated within \(S\) by two affine bit conditions. To isolate zero, choose a functional that is one on four of the five nonzero symbols. Such a functional exists because their only relation is their five-term sum. Its zero set meets \(S\) in zero and the remaining symbol. A second functional separates those two points.

For a different symbol \(a\), translate \(S\) by \(a\) and repeat this argument at zero. Translation preserves the sum of the six symbols and the absence of four distinct elements summing to zero. Hence the five nonzero differences again have their five-term relation and any four are independent, which justifies the same choice of two conditions. Translating the conditions back makes them affine conditions on the original set.

Fix all symbols of a word except one. For each of the fixed positions multiply the Fourier summands by the indicators of its two isolating conditions. Each indicator is half the sum or difference of two characters. The resulting one-coordinate transform is thus a signed sum of ambient transform values divided by \(2^{2(m-1)}\), after setting the outside frequencies to zero. Every ambient value is divisible by \(4^m\) under the hypothesis. Consequently every value of this one-coordinate transform is divisible by four.

Write \(c_0,c_1,\ldots,c_5\) for the six weights on the chosen coordinate line. A character can be negative on any prescribed pair among the five nonzero symbols and positive on the other three: this pattern respects their sole relation because its weight is even. Subtracting the transform value at that frequency from its value at zero gives
\[
                               2(c_i+c_j)\in4\mathbb Z
                               \qquad(1\le i<j\le5).
\]
The two transform values are multiples of four, and their difference has the displayed form because precisely the two indicated signs change. It follows that all five nonzero-symbol weights have the same parity. The transform value at zero is also divisible by four, so its sum of six coefficients is even; the sixth coefficient \(c_0\) therefore has that same parity.

Thus every coordinate line has constant coefficient parity. Starting at the all-zero word, whose weight is one, and changing one coordinate at a time shows that every weight is odd. Since the allowed weights were \(0,1,-1\), all of them are now signs.

Parseval's identity gives
\[
                  \sum_{y\in(\F^4)^m}H(y)^2
                    =16^m\sum_{x\in S^m}W(x)^2
                    =16^m6^m.
\]
The first equality uses the unnormalized Fourier transform on a group of size \(16^m\). The second uses the sign values just proved and the \(6^m\) words in \(S^m\). Every nonzero Fourier value has square \(16^m\) by hypothesis. Hence its support has exactly \(6^m\) elements.

The transform \(H\) belongs to \(\mathcal C^{\otimes m}\), because its character indices range over \(S^m\). Lemma~\ref{lem:tensor-support} therefore factors \(H\) into one-coordinate functions. Inverting the character transforms factors \(W\) into local functions as well. Since their values at zero have product \(W(0)=1\) by the assumed normalization, none vanishes there; normalize each local factor at zero. Their product remains \(W\), and each normalized factor is a coordinate line of \(W\), so every local value is a sign.

Each local transform has support exactly six. Indeed, Lemma~\ref{lem:tensor-support} gives at least six for each, while the support of their product has size \(6^m\). Now suppose a local sign factor had an even number of negatives. Every character changes an even number of the five nonzero signs, because those five symbols sum to zero, and leaves the zero symbol unchanged. Multiplying by a character would preserve even parity of the number of negatives. A sum of six signs with an even number of negatives cannot vanish, since vanishing would require exactly three negatives. The transform would consequently be nonzero at all sixteen frequencies, contradicting its support size. Each local factor therefore has an odd number of negative values.
\end{proof}

\begin{corollary}\label{cor:row-space-support}
For every sufficiently large \(m\), there are full-rank five-vector instances on which every weight satisfying Theorem~\ref{thm:rigidity} has at least \(2^{m/100-1}\) nonzero Fourier values on the actual row space. In particular, its restricted transform cannot vanish identically.
\end{corollary}

\begin{proof}
Let \(\sigma\) be the local sign pattern that is negative at zero and positive at the other five symbols. Every odd local sign pattern is, up to a global sign, \(\sigma\) multiplied by a character. To see this, divide the pattern by \(\sigma\). The resulting pattern has an even number of negatives. A global sign can make its value at zero positive without changing that parity, since there are six entries. Its restriction to the other five positions is then an even pattern, and hence a character restriction because the five-term sum is their only relation.

The Fourier transform of \(\sigma\) is nonzero exactly at frequencies with zero or four negatives among the five nonzero symbols. Its value is four minus twice the number of negatives, and that number is even, which proves the assertion. In the space \(G\) of Section~\ref{sec:weights}, these six frequencies are zero together with a star: a pattern with four ones and zeroth coordinate zero is the complement of a pair incident to the zeroth position. Character multiplication translates Fourier support, while a global sign leaves the support unchanged. Theorem~\ref{thm:rigidity} thus makes every relevant ambient support a product of translates of these six-element sets.

Enlarge the family of products in the random-map proof of Lemma~\ref{lem:simultaneous-products} to include all such products of translates. Their local sizes remain six, and translation preserves the absolute value of every character coefficient. The relative-variance bound for a pattern with no hyperplanes therefore applies to all of them. The cardinality bound in the reserved-column union bound counts all subsets of the local sixteen-point space, so it remains valid for this enlarged family. The degree argument for many hyperplanes is unnecessary for the added products.

We may consequently choose one injective map satisfying both the original product bounds and these translated-support bounds. The corresponding full-rank instance has the stated number of nonzero Fourier values on its row space, simultaneously for every weight in the theorem.
\end{proof}

The ambient hypothesis in Theorem~\ref{thm:rigidity} is used when the proof isolates one coordinate by averaging Fourier translates. The result therefore concerns weights with the prescribed bound and divisibility at every ambient frequency. Weights constrained only on the row space, larger integer weights, and constructions that pair different nonzero frequencies remain outside this argument. The main completeness theorem supplies actual common zeros in bijection with leaves; the directed construction additionally permits the four-or-zero functional of Theorem~\ref{thm:five}.

\section{Further questions}\label{sec:questions}

Theorem~\ref{thm:main} classifies the original Chevalley search problem
over the binary field under the ordinary degree-sum condition. The
restriction to characteristic two is used both in the read equation
and in the three-color argument. Extending the construction to an odd
prime would require an analogue that controls inconsistent reads while
retaining the strict degree surplus.

The determinant formulation also isolates a precise question about
directed search. The Fourier construction in
Proposition~\ref{prop:primal-dual} may return a feasible vector from the
orthogonal complement. A reduction that always converts an allowed
output to a nonzero feasible vector in the original space would place
these complete instances in \(\PPAD\). The weight results identify
restrictions on two approaches to that conversion. They leave open
methods with more general weights, identities that hold only on the
relevant subspace, and cancellations involving different nonzero
Fourier coefficients.

\paragraph{AI Use Statement.}
This work resulted from extensive interaction between the author and OpenAI Astra, with the
author providing suggestions and critically checking Astra’s responses through iterative exchanges.
OpenAI Astra was also used in writing and revising the manuscript through detailed prompts
from the author, with Gemini Argon assisting in some parts. The author directed the process
and evaluated the proposed ideas and arguments. Lean formalization files associated with the
main qualitative algorithmic statements and supporting results are available on GitHub https://github.com/hajiaghayi/Chevalley.

%

\bibliographystyle{abbrvnat}
\bibliography{Quadratic_Chevalley_STOC_FOCS}

@article{Papadimitriou1994,
  author = {Papadimitriou, Christos H.},
  title = {On the Complexity of the Parity Argument and Other Inefficient Proofs of Existence},
  journal = {Journal of Computer and System Sciences},
  volume = {48},
  number = {3},
  pages = {498--532},
  year = {1994},
  doi = {10.1016/S0022-0000(05)80063-7}
}

@inproceedings{BIQSY2017,
  author = {Belovs, Aleksandrs and Ivanyos, G{\'a}bor and Qiao, Youming and Santha, Miklos and Yang, Siyi},
  title = {On the Polynomial Parity Argument Complexity of the {Combinatorial Nullstellensatz}},
  booktitle = {32nd Computational Complexity Conference (CCC 2017)},
  editor = {O'Donnell, Ryan},
  series = {Leibniz International Proceedings in Informatics (LIPIcs)},
  volume = {79},
  pages = {30:1--30:24},
  publisher = {Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik},
  year = {2017},
  doi = {10.4230/LIPIcs.CCC.2017.30},
  url = {https://drops.dagstuhl.de/entities/document/10.4230/LIPIcs.CCC.2017.30},
  eprint = {1710.08602},
  archivePrefix = {arXiv}
}

@inproceedings{GKSZ2020,
  author = {G{\"o}{\"o}s, Mika and Kamath, Pritish and Sotiraki, Katerina and Zampetakis, Manolis},
  title = {On the Complexity of Modulo-$q$ Arguments and the {Chevalley--Warning} Theorem},
  booktitle = {35th Computational Complexity Conference (CCC 2020)},
  editor = {Saraf, Shubhangi},
  series = {Leibniz International Proceedings in Informatics (LIPIcs)},
  volume = {169},
  pages = {19:1--19:42},
  publisher = {Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik},
  year = {2020},
  doi = {10.4230/LIPIcs.CCC.2020.19},
  url = {https://drops.dagstuhl.de/entities/document/10.4230/LIPIcs.CCC.2020.19},
  eprint = {1912.04467},
  archivePrefix = {arXiv}
}

@inproceedings{AGR2026,
  author = {Aldi, Marco and Gharibian, Sevag and Rudolph, Dorian},
  title = {An Unholy Trinity: {TFNP}, Polynomial Systems, and the Quantum Satisfiability Problem},
  booktitle = {17th Innovations in Theoretical Computer Science Conference (ITCS 2026)},
  editor = {Saraf, Shubhangi},
  series = {Leibniz International Proceedings in Informatics (LIPIcs)},
  volume = {362},
  pages = {7:1--7:24},
  publisher = {Schloss Dagstuhl--Leibniz-Zentrum f{\"u}r Informatik},
  year = {2026},
  doi = {10.4230/LIPIcs.ITCS.2026.7},
  url = {https://drops.dagstuhl.de/entities/document/10.4230/LIPIcs.ITCS.2026.7}
}

@misc{DGH2026,
  author = {Demaine, Erik D. and Gasarch, William and Hajiaghayi, Mohammad T.},
  title = {Computational Intractability: A Guide to Algorithmic Lower Bounds},
  year = {2026},
  note = {Draft of February 16, 2026. Open Problem 22.51, p.~443},
  url = {https://hardness.mit.edu/drafts/2026-02-16.pdf}
}

@inproceedings{BCEIP1995,
  author = {Beame, Paul and Cook, Stephen and Edmonds, Jeff and Impagliazzo, Russell and Pitassi, Toniann},
  title = {The Relative Complexity of {NP} Search Problems},
  booktitle = {Proceedings of the Twenty-Seventh Annual ACM Symposium on Theory of Computing (STOC 1995)},
  pages = {303--314},
  publisher = {ACM},
  year = {1995},
  doi = {10.1145/225058.225147},
  url = {https://homes.cs.washington.edu/~beame/papers/stocsearch.pdf}
}

@inproceedings{FG2018,
  author = {Filos-Ratsikas, Aris and Goldberg, Paul W.},
  title = {Consensus Halving Is {PPA}-Complete},
  booktitle = {Proceedings of the 50th Annual ACM SIGACT Symposium on Theory of Computing (STOC 2018)},
  pages = {51--64},
  publisher = {ACM},
  year = {2018},
  doi = {10.1145/3188745.3188880},
  url = {https://www.cs.ox.ac.uk/people/paul.goldberg/papers/stoc18-ch.pdf}
}

@misc{DGH2023,
  author = {Demaine, Erik D. and Gasarch, William and Hajiaghayi, Mohammad T.},
  title = {Computational Intractability: A Guide to Algorithmic Lower Bounds},
  year = {2023},
  note = {Draft of October 15, 2023. Open Problem 23.51, p.~460},
  url = {https://hardness.mit.edu/drafts/2023-10-15.pdf}
}

@inproceedings{FG2019,
  author = {Filos-Ratsikas, Aris and Goldberg, Paul W.},
  title = {The Complexity of Splitting Necklaces and Bisecting Ham Sandwiches},
  booktitle = {Proceedings of the 51st Annual ACM SIGACT Symposium on Theory of Computing (STOC 2019)},
  pages = {638--649},
  publisher = {ACM},
  year = {2019},
  doi = {10.1145/3313276.3316334},
  url = {https://www.cs.ox.ac.uk/people/paul.goldberg/papers/1805.12559.pdf},
  eprint = {1805.12559},
  archivePrefix = {arXiv}
}
\end{document}